\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace,longtable}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks,	linkcolor={red!50!black},	citecolor={blue!50!black},	urlcolor={blue!75!black},
pdftitle={Mahler Entropy of Cluster Maps and Cluster Algebras},pdfauthor={},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\allowdisplaybreaks[2]
\title{Mahler Entropy of Cluster Maps and Cluster Algebras}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\date{}

\begin{document}
\begin{abstract}
We prove Hone's conjecture that Mahler entropy equals algebraic entropy for coefficient-free skew-symmetrizable cluster algebras. The common entropy is finite precisely for finite mutation type. For a single cluster map the conjectured equality fails even when degrees grow exponentially and Mahler measures grow quadratically. We prove that regularized Mahler entropy exists in every seed. For maps of positive algebraic entropy, the ratio of regularized Mahler entropy to algebraic entropy takes finitely many values as the seed varies. A finite procedure selects the initial seed or a neighbor where the measures are comparable to the degrees, so the ratio $1$ always occurs. Conversely, every finite subset of $\Q\cap[0,1]$ containing $1$ occurs for a connected quiver.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Multiplication by $1+x$ raises the degree of a polynomial in $x$ and
leaves its \emph{logarithmic Mahler measure} unchanged. Can factors of
measure zero account for exponential degree growth under cluster mutation?

Consider a cyclically oriented square with three arrows on each side.
Mutate at one pair of opposite vertices and interchange their labels,
then do the same at the other pair. Write the variables in the two
pairs as $(ru,u)$ and $(sv,v)$. One step fixes $r,s$ and sends $u,v$ to
\[ u'=\frac{(1+s^3)v^3}{ru},\qquad v'=\frac{(1+r^3)(u')^3}{sv}. \]
All four coordinates have measure zero at every iterate, yet their
degrees grow like $((3+\sqrt5)/2)^{2n}$. On the same square, if we
maximize the measure over all sequences of $n$ individual mutations,
we obtain doubly exponential growth.

Hone conjectured equality of algebraic and Mahler entropy both for a
single cluster map and for the full cluster algebra
\cite[Conjecture~1.7]{Hone}. We disprove the first assertion even
when the maximum measure is positive for every $n\ge1$, and prove the
second.

\medskip
\noindent\textbf{Cluster maps.}
We work with a coefficient-free \emph{seed} $(x,B)$ of rank $d$.
The \emph{cluster} $x=(x_1,\ldots,x_d)$ consists of algebraically
independent variables, all mutable. The integral exchange matrix
$B=(b_{ij})$ is skew-symmetrizable, so $DB$ is skew-symmetric
for some positive diagonal matrix $D$. We draw an arrow $i\to j$
when $b_{ij}>0$. In the skew-symmetric case the resulting
\emph{quiver} has $b_{ij}$ arrows from $i$ to $j$ for each such pair. A seed is \emph{connected} if the underlying
undirected graph is connected.

Write $[a]_+=\max(a,0)$. The \emph{mutation} $\mu_k$ fixes $x_i$ for $i\ne k$
and replaces $x_k$ by $x'_k$, where
\[ x'_k=E_k/x_k,\qquad E_k=\prod_i x_i^{[b_{ik}]_+}+\prod_i x_i^{[-b_{ik}]_+}. \]
We call $E_k$ the \emph{exchange polynomial}. The mutation negates the entries in row and column $k$ and adds
$[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+$ to each remaining
$b_{ij}$. We use columns for exchanges, transposing the convention of
\cite[(1.8)]{Hone}. By the Laurent phenomenon and positivity
\cite[Theorem~3.1]{FZI}, \cite[Theorem~4.10]{GHKK}, each cluster
variable is a Laurent polynomial with nonnegative integer coefficients
in every cluster. We use $\mu_k x$ for the neighboring cluster
obtained by mutation at $k$.

For a nonzero rational function $P$, we write
\[ m_x(P)=\int_{\T^d}\log|P(x)|\,d\mu(x),\qquad \T=\{z\in\C:|z|=1\}, \]
where $\mu$ is Haar probability measure. We usually abbreviate $m_x$
to $m$ and call it the Mahler measure. The logarithm is integrable,
$m$ is additive on products, and Jensen's formula gives $m(P)\ge0$
for nonzero integral Laurent polynomials.

A sequence of mutations followed by a permutation of the labels
is a \emph{mutation loop} if the resulting matrix is $B$. The associated
\emph{cluster map}
$F$ is birational. Its pullback $F^*P=P\circ F$ takes clusters to clusters.
We use the projective degree of $F^n$ and the largest of the
individual Mahler measures,
\[ D_n=\deg_{\mathbb P^d} F^n,\qquad M_n=\max_i m_x((F^*)^n x_i). \]
The projective degree is the common degree of a homogeneous
representation with no common factor. For a rational function $P$,
the degree $\deg[1:P]$ is the larger of the total degrees of its
reduced numerator and denominator. The degree of $F^n$ lies between the maximum
and the sum of the degrees of the rational coordinates, as one sees
by clearing denominators. By submultiplicativity, the \emph{dynamical
degree} $\delta=\lim_{n\to\infty} D_n^{1/n}$ exists. Fixed birational
changes on either side affect $D_n$ by at most constant factors.

The \emph{algebraic entropy} is $\log\delta$. Hone defines the
\emph{Mahler entropy} by $\lim_{n\to\infty}n^{-1}\log M_n$
\cite[(1.21)]{Hone} when this limit is defined. To include seeds
with $M_n=0$, we use the \emph{regularized Mahler entropy}
$\lim_{n\to\infty}n^{-1}\log(1+M_n)$. The two limits agree if
$M_n$ is eventually positive, by Lemma~\ref{lem:raw} below.
We write $\ll$ and $\asymp$ for one-sided and two-sided bounds
up to positive constants independent of the iterate or word.

For a fixed map we distinguish the \emph{input cluster} $u$,
whose variables range independently over the unit circle, from the
\emph{observation cluster} $y$, whose variables we iterate. We write $M_n(u;y)=\max_i m_u((F^*)^n y_i)$.
Thus $M_n=M_n(x;x)$, and $M_n(u;u)$ measures the conjugate of $F$
in the coordinates $u$. Changing $y$ alone leaves the torus of
integration fixed. When we vary the seed of a cluster map, we use
the same cluster for input and observation.

\begin{maintheorem}[Entropy ratios for one map]\label{thm:gap}
There is a cluster map on a connected seed of rank ten for which
\[ D_n\asymp\left(\frac{3+\sqrt5}{2}\right)^{2n},\qquad M_n=2m(1+X+Y)n(n+1)>0\quad(n\ge1), \]
where $X,Y$ are independent variables.

More generally, let $S\subset\Q\cap[0,1]$ be finite and contain $1$.
There is a cluster map with $\delta>1$ on a connected
quiver with at most $4|S|+2$ vertices for which the ratios of
regularized Mahler entropy to algebraic entropy, as the seed varies,
form exactly $S$. Each ratio occurs in a seed with $M_n>0$ for
every $n\ge1$.
\end{maintheorem}

\noindent\textbf{Cluster algebras.}
The \emph{cluster algebra} is the $\Z$-algebra generated by all
cluster variables. A \emph{word} $w$ is a sequence of $|w|$ mutations,
with repetitions allowed. Let $X_w$ be the resulting cluster starting
from $(x,B)$. We consider
\[ \mathcal D_n=\max_{|w|\le n,\,i}\deg[1:X_{w,i}],\qquad \mathcal M_n=\max_{|w|\le n,\,i}m_x(X_{w,i}). \]
The \emph{mutation class} of $B$
consists of all exchange matrices obtained from $B$ by mutation.

\begin{maintheorem}[Maxima over mutation words]\label{thm:words}
The limits
\[ \lim_{n\to\infty}\frac{\log\mathcal D_n}{n} =\lim_{n\to\infty}\frac{\log(1+\mathcal M_n)}{n} \]
exist in $[0,+\infty]$ and are independent of the initial seed.
They are finite precisely when the mutation class of $B$ is finite.
If it is infinite, then
\[ \log\mathcal D_n\asymp\log\mathcal M_n\asymp\varphi^n,\qquad \varphi=(1+\sqrt5)/2. \]
For $d\ge2$ the same conclusions hold with words of length exactly
$n$ and with $\log\mathcal M_n$ in place of $\log(1+\mathcal M_n)$,
as in \cite[(1.10), (1.23)]{Hone}.
\end{maintheorem}

In rank one, words of length exactly $n$ give $x_1$ for even $n$
and $2/x_1$ for odd $n$, so the unregularized logarithm is undefined
at every even time. Also, a finite mutation class of matrices can
give infinitely many cluster variables.

\medskip
\noindent\textbf{Dependence on the seed.}
A \emph{grading} assigns real weights to the variables so that
the two monomials of each exchange have equal weight. The space of gradings is $H=\ker(B^{\mathsf T}\colon\R^d\to\R^d)$.
Mutation transports gradings linearly. A loop induces an automorphism
$K$ of $H$ preserving the lattice $H\cap\Z^d$. We write $\rho(K)$
for its spectral radius, with $\rho(K)=1$ if $H=0$.

The rescalings $x_i\mapsto t^{h_i}x_i$ for $h\in H\cap\Z^d$ and
$t\in\C^*$ generate the \emph{grading torus}. The quotient of
$(\C^*)^d$ by this torus has character lattice $L=H^\perp\cap\Z^d$.
Here we identify a \emph{character} $x^\beta=\prod_i x_i^{\beta_i}$
with its exponent vector $\beta\in\Z^d$.
The loop induces a birational map $f$ on the quotient. In coordinates
given by a basis of $L$, let $d_n$ denote the projective degree of
$f^n$ and $\delta_q=\lim_{n\to\infty} d_n^{1/n}$ its dynamical
degree. We take $d_n=\delta_q=1$ if the quotient is a point.

\begin{maintheorem}[Growth in a fixed seed]\label{thm:fixed}
We have $\delta=\max\{\delta_q,\rho(K)\}$. For each input cluster
$x$ we can compute a real algebraic number $\theta_x\ge1$ and
an integer $k_x\ge0$ from the mutation loop, independently of
$\delta_q$, such that for every fixed observation cluster $y$,
\[ \Lambda_x:=\lim_{n\to\infty}(1+M_n(x;y))^{1/n} =\max\{\delta_q,\theta_x\}. \]
If $\delta_q>1$, then $M_n(x;y)\gg_y d_n$ for all large $n$.
If $\theta_x>1$, it is an eigenvalue of $K$ with a nonzero
eigenvector giving a nonnegative grading in every cluster.

If $\theta_x>\delta_q$, there is a fixed irreducible Laurent
polynomial $p$ over $\Q$, with relatively prime integer
coefficients and $m_x(p)>0$, such that
\[ M_n(x;y)\asymp_y\max_i\ord_p\bigl((F^*)^n y_i\bigr) \asymp_y n^{k_x}\theta_x^n . \]
Here $\ord_p$ denotes multiplicity in the Laurent factorization
in $x$.
\end{maintheorem}

In particular, the two entropies agree in every seed if
$\rho(K)\le\delta_q$. This includes every exchange matrix of
corank at most one, since an automorphism of a rank-one lattice
acts by $1$ or $-1$.

\begin{maintheorem}[Choice of input cluster]\label{thm:recovery}
Suppose $\delta>1$. We can choose $u$ among
$x$ and its neighbors so that
\[ M_n(u;y)\asymp_y D_n \]
for every fixed observation cluster $y$ and all sufficiently large
$n$. A finite procedure selects such a cluster without computing
$\delta$.
If $\delta=1$, the regularized entropy vanishes for every pair $u,y$.
\end{maintheorem}

For $\delta>1$ the possible ratios lie in the finite set
consisting of $\log\delta_q/\log\delta$ and
$\log\lambda/\log\delta$ for positive eigenvalues $\lambda>\delta_q$
of $K$. The ratio $1$ always occurs. Thus Theorem~\ref{thm:gap}
characterizes the sets of ratios contained in $\Q$. Irrational
ratios occur as well, even in rank ten
(Example~\ref{ex:irrational}).

\medskip
\noindent\textbf{Outline of the proofs.}
Hone observed that a monomial map can have positive algebraic
entropy while all its coordinate measures vanish
\cite[Remark~1.8]{Hone}. The square above gives a
cluster map that acts by monomials over a field of invariant ratios.
In Section~\ref{sec:examples} we use several such squares to construct
the examples in Theorem~\ref{thm:gap}. Theorem~\ref{thm:fixed}
will exclude additional ratios.

Fordy and Hone \cite[\S2]{FH} and Cruz and Sousa-Dias \cite{CSD}
developed monomial reductions of periodic quiver maps.
Ishibashi and Kano \cite{IK} related the algebraic entropy of
sign-stable mutation loops to their tropical dynamics.
We use the quotient by the grading torus without a sign-stability
hypothesis. A factor of a cluster variable may occur with arbitrarily
large multiplicity. In a reduced coordinate of the quotient map,
however, its multiplicity is bounded independently of the iterate.
We prove this bound in Section~\ref{sec:estimates} and use it in
Section~\ref{sec:quotient} to control the exponents in both the
numerator and the denominator. We then trace every Laurent factor
back to a factor of the first iterate. This reduces the study of
growth above $\delta_q$ to finitely many sequences of multiplicities.
In Section~\ref{sec:recovery} we compare degree growth with height
growth along the orbit of $(1,\ldots,1)$. If a factor accounts for
a substantial part of the degree but has measure zero, one mutation
makes its measure positive. Appendix~\ref{app:algorithm} gives the
finite calculations in Theorems~\ref{thm:fixed} and~\ref{thm:recovery}.

For arbitrary words we prove Theorem~\ref{thm:words} in two steps.
In Section~\ref{sec:words} we find a sequence of mutations on three
vertices that gives the required growth whenever the mutation class
is infinite. In Section~\ref{sec:finite} we use the classification of
finite mutation classes to bound factor multiplicities linearly
in the length of the word.

\section{Changing the seed on a doubled quiver}\label{sec:examples}

The two terms of an exchange polynomial trade places when we
negate the corresponding column. We use pairs of opposite columns
to construct a map that fixes half the coordinates and acts by
monomials in the others. A single mutation changes the Mahler
measures of the coefficients in these monomials.

\subsection{Pairs of opposite columns}
Let $C=(c_{ij})$ be a skew-symmetric integral matrix with no zero
column. We replace each vertex $i$ by two vertices $i^+,i^-$.
Listing the positive labels first, we take
\[ B=\begin{pmatrix}C&-C\\-C&C\end{pmatrix},\qquad a_{ij}=|c_{ij}|,\qquad r_i=x_{i^+}/x_{i^-},\quad z_i=x_{i^-}. \]
The change from $x$ to $(r,z)$ is a monomial change of coordinates
with determinant $\pm1$ on the exponent lattice. In particular it
preserves Haar measure on the unit torus.

Let $\sigma_i$ mutate at both $i^+$ and $i^-$ and then interchange their
labels. The two mutations commute since these vertices are nonadjacent.
Outside the pair, the two corrections to the matrix cancel because
the corresponding columns and rows are opposite. The transposition
undoes the sign changes, so $\sigma_i$ restores $B$ and is an involution.
Every composition of the $\sigma_i$ is a mutation loop, since we can move
all permutations to the end by relabeling subsequent mutations.

For an exponent vector $\beta$ we write $r^\beta=\prod_j r_j^{\beta_j}$
and apply $[\,\cdot\,]_+$ componentwise. If $C_i$ is column $i$ of
$C$, let $P_i=r^{[C_i]_+}+r^{[-C_i]_+}$ and $g_i=P_i/r_i$.
The two vertices are \emph{partners} in the terminology of
Garcia Elsener, Lampe and Smertnig \cite[Definition~2.6]{GLS}.
In fact they have the same exchange polynomial
$P_i\prod_j z_j^{a_{ij}}$. Thus $\sigma_i$ fixes all the ratios $r_j$
and changes only $z_i$, by
\[ z_i\longmapsto \frac{g_i}{z_i}\prod_j z_j^{a_{ij}}. \]
Each $P_i$ is a monomial times $1+\chi$ for a nonconstant character
$\chi$ of the torus. Since $\chi$ sends Haar probability to Haar
probability on the circle, $m(g_i)=0$ by Jensen's formula. It follows
by additivity that every coordinate of every composition has measure
zero in the original cluster.

Now mutate at $i^+$ alone. Denote the neighboring cluster by $S_i$
and the new variable by $X$. In this cluster all $z_j$ and the ratios
$r_j$ for $j\ne i$ have the same expressions as before, while
$r_i=P_i\prod_j z_j^{a_{ij}}/(Xz_i)$. Every ratio still has measure
zero. The measures of the coefficients $g_j$, however, are
\begin{equation}\label{eq:pair-forcing} m_{S_i}(g_j)=a_{ij}\kappa,\qquad \kappa=m(1+X+Y)>0. \end{equation}
Indeed, if $a_{ij}>0$, one term of $P_j$ contains $r_i^{a_{ij}}$
and the other is independent of $r_i$. On fixing the other inputs
on the unit circle, Jensen's formula in $X$ gives
$a_{ij}\log^+|P_i|$, where $\log^+t=\log\max(1,t)$.
The ratio of the two terms of $P_i$ is a nonconstant character
independent of $X$. The mean of $\log^+|P_i|$ is therefore the
circle mean of $\log^+|1+e^{i\theta}|$, which is positive and
equals $\kappa$ by Jensen's formula in $Y$. If $a_{ij}=0$, neither term
of $P_j$ involves $r_i$ and the measure is zero. For an evaluation
of $\kappa$ see Smyth \cite[Example~5]{Smyth}.

\subsection{The four-cycle}
Suppose $i$ and $j$ are joined by $q\ge2$ arrows. When these are
the only vertices, doubling gives the square
\[
 \begin{array}{ccc}
  i^+&\xrightarrow{\quad q\quad}&j^+\\[-2pt]
  \big\uparrow&&\big\downarrow\\[-2pt]
  j^-&\xleftarrow{\quad q\quad}&i^-
 \end{array}
 \qquad\qquad P_i=1+r_j^q,\qquad P_j=1+r_i^q .
\]
Here each side has multiplicity $q$. In the general case as well,
$\sigma_j\circ \sigma_i$ acts on $u=z_i$ and $v=z_j$ by
\begin{equation}\label{eq:edge} u'=\gamma_1 v^q/u,\qquad v'=\gamma_2(u')^q/v, \end{equation}
where $\gamma_1,\gamma_2$ are $g_i,g_j$ multiplied by monomials
in the fixed $z_k$ with $k\ne i,j$. The exponent matrix and its
spectral radius are
\[ W_q=\begin{pmatrix}-1&q\\-q&q^2-1\end{pmatrix},\qquad \lambda_q=\left(\frac{q+\sqrt{q^2-4}}2\right)^2. \]

\begin{lemma}\label{lem:edge}
The degree of the $n$th iterate of \eqref{eq:edge} is
$\asymp\lambda_q^n$ for $q>2$ and $O((n+1)^2)$ for $q=2$.
Suppose $j$ is a leaf and use $S_j$ as both input and observation
cluster. The measures $U_q(n),V_q(n)$ of the iterates of $u,v$
satisfy $qU_q(n)=V_q(n)+V_q(n-1)$ for $n\ge1$, with $V_q(0)=0$.
The largest coordinate measure is $V_q(n)$, given by
\begin{equation}\label{eq:visible-rate}
 V_2(n)=2\kappa n(n+1),\qquad
 V_q(n)=\frac{\kappa q^2}{q^2-4}
 \left(\frac{\lambda_q^{n+1}+\lambda_q^{-n}}{\lambda_q+1}-1\right)
 \quad(q>2).
\end{equation}
\end{lemma}

\begin{proof}
The exponents of $u,v$ in the $n$th iterate form $W_q^n$.
The exponents of the coefficients are bounded by a constant times
$\sum_{k<n}\|W_q^k\|$. For $q>2$ the eigenvalues are
$\lambda_q^{\pm1}$, so clearing denominators gives the degree upper
bound. The largest absolute order along $u=0$ or $v=0$ is the
largest absolute entry of $W_q^n$, which gives the reverse bound.
Here the coefficients are independent of $u,v$ in the $(r,z)$
coordinates. For $q=2$, $(W_2-I)^2=0$, so the sum is $O(n^2)$.

By \eqref{eq:pair-forcing}, $\gamma_1,\gamma_2$ have measures
$q\kappa,0$ in $S_j$. Suppressing $q$ in the subscripts, we obtain
\[ U(n+1)+U(n)=q\kappa+qV(n),\qquad V(n+1)+V(n)=qU(n+1). \]
Eliminating $U$ gives
\[ V(n+1)-(q^2-2)V(n)+V(n-1)=q^2\kappa,\qquad V(0)=0,\quad V(1)=q^2\kappa. \]
For $q=2$ the second difference is constant. For $q>2$ adding
$q^2\kappa/(q^2-4)$ to $V(n)$ gives the homogeneous recurrence
with roots $\lambda_q^{\pm1}$. This yields \eqref{eq:visible-rate}.

The observation at $j^+$ is now $P_j u^q/(r_jv)$ since $j$ is
a leaf. Its measure at time $n$ is $qU(n)-V(n)=V(n-1)$.
At $i^+$ the measure is $U(n)$. All other pairs are fixed, so
$V(n)$ is the maximum since it increases and $q\ge2$.
\end{proof}

\subsection{Connected examples with prescribed ratios}
Start with a central vertex $c$ and attach finitely many paths of
length two. On the path indexed by $a$, take arrows
$c\xrightarrow{1}i_a\xrightarrow{q_a}j_a$ with $q_a\ge2$.
Double the quiver as above. It remains connected, since each edge
of the original graph gives a complete bipartite graph on the two
corresponding pairs. For positive integers $\ell_a$ define
\[ G=\prod_a(\sigma_{j_a}\circ \sigma_{i_a})^{\ell_a},\qquad F=\sigma_c\circ G\circ \sigma_c,\qquad \Delta=\max_a\lambda_{q_a}^{\ell_a}. \]
The factors of $G$ commute. Each fixes the central pair and acts
only on its own path. We conjugate by $\sigma_c$ so that the central
variables also have infinite orbits.

\begin{proposition}\label{prop:arms}
Suppose $\Delta>1$. Then $D_n\asymp\Delta^n$ for $F$.
For every $a$, in the seed obtained by mutation at $j_a^+$,
we have $M_n=V_{q_a}(\ell_a n)$ for $n\ge1$.
Every variable of this seed has infinite orbit.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:edge} gives the degree estimate for $G^n$, and hence
for $F^n=\sigma_c\circ G^n\circ \sigma_c$. In the cluster $S_{j_a}$, the
only $g_i$ of positive measure is $g_{i_a}$, by \eqref{eq:pair-forcing}.
The first $\sigma_c$ leaves every $z_i$ of measure zero. During $G^n$
the central pair stays fixed and the measures on all other paths
remain zero. On path $a$ we can therefore apply the same recurrence
as in Lemma~\ref{lem:edge}. The final $\sigma_c$ gives each central
variable measure $U_{q_a}(\ell_a n)$ and leaves the observation at
$j_a^+$ unchanged. This proves the formula for the maximum.

The measures of both central variables and all four variables on
path $a$ are unbounded. On a different path $b$, vary $z_{j_b}$
with all ratios and all other $z_i$ fixed. This leaves the first
application of $\sigma_c$ unchanged. The exponents of $z_{j_b}$ in
the iterated $z_{i_b},z_{j_b}$ form the second column of
$W_{q_b}^{\ell_b n}$, and multiplication by the fixed ratios gives
the same exponents for the other two variables. For $q=q_b$ the
two entries of this column at power $m$ satisfy
$t_{m+2}=(q^2-2)t_{m+1}-t_m$ by Cayley--Hamilton. Their first two
values are respectively $0,q$ and $1,q^2-1$, so both grow without
bound even for $q=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap} when $0\in S$]
Two paths with $q_1=3$, $q_2=2$ and $\ell_1=\ell_2=1$ give ten
variables. Mutating at $j_2^+$ gives the quadratic maximum by
\eqref{eq:visible-rate} and Proposition~\ref{prop:arms}.

When $0\in S$, write the elements of $S$ as $j/k$ with
a common denominator $k$. For each $j>0$ take a path with $q_j=3$
and $\ell_j=j$. For $j=0$ take $q_0=2$ and $\ell_0=1$. Since
$1\in S$, we have $\Delta=\lambda_3^k$. The neighboring clusters
in Proposition~\ref{prop:arms} realize all the prescribed ratios,
with strictly positive maxima. The central pair and the $|S|$
paths give $4|S|+2$ vertices.

To exclude other ratios we apply Theorem~\ref{thm:fixed}, proved
independently in Section~\ref{sec:quotient}. Conjugation by $\sigma_c$
does not change the spectrum of the grading action or the dynamical
degree on the quotient, so we compute both for $G$. The grading
space $H$ contains the subspace $H_0=\{(h,h)\}$ of weights equal
within each pair. Every quotient character is therefore a monomial
in the ratios $r_i$, which $G$ fixes. Thus $\delta_q=1$.
Differences of weights within the pairs determine the class in
$H/H_0$, so $G$ acts trivially on this space as well. On $H_0$
the central weight is fixed. On the subspace where that weight
vanishes, \eqref{eq:edge} gives the direct sum of the matrices
$W_{q_j}^{\ell_j}$. Hence every eigenvalue greater than one is
$\lambda_3^j$ for some $j/k\in S$. Theorem~\ref{thm:fixed} now
gives the claim.
\end{proof}

\subsection{Prescribing a positive minimum}

To make the smallest ratio positive, we add a recurrence whose
degree growth occurs on the quotient. Consider the shift $J$ on
four consecutive terms of
\begin{equation}\label{eq:shift} Z_{a+4}Z_a=Z_{a+1}Z_{a+3}+Z_{a+2}^3. \end{equation}
This is a period-one quiver recurrence in the sense of
Fordy and Hone \cite[\S\S2--3]{FH}. Its exchange matrix is
\[ A=\begin{pmatrix}
 0&-1&3&-1\\ 1&0&-4&3\\ -3&4&0&-1\\ 1&-3&1&0
 \end{pmatrix}. \]
Mutation at the first vertex followed by a cyclic shift to the
left restores $A$.

\begin{lemma}\label{lem:shift}
We have $\deg J^n\asymp\varphi^n$. In the initial cluster
$(Z_0,Z_1,Z_2,Z_3)$ we have $m(Z_t)>0$ for every $t\ge6$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:axes} below we can compute the degree from the
tropical shift $T$. Starting at $-e_1$, it produces the sequence
\[ a_{t+4}+a_t=\max(a_{t+1}+a_{t+3},3a_{t+2}),\qquad (a_0,a_1,\ldots)=(-1,0,0,0,1,1,3,4,8,11,\ldots). \]
From $t=4$ on, extend the sequence by $a_{t+4}=3a_{t+2}-a_t$.
Then $b_t=3a_{t+2}-a_{t+1}-a_{t+3}$ satisfies the same linear
recurrence, with $(b_4,b_5,b_6,b_7)=(4,1,9,4)$. Both parity
subsequences of $b_t$ are positive and increasing. Thus the
extension agrees with the tropical recurrence. The two parity
subsequences of $a_t$ also increase, with characteristic roots
$\varphi^2,\varphi^{-2}$, so $a_t\asymp\varphi^t$.

Each $-e_i$ reaches $-e_1$ after $i-1$ steps. To bound the positive
directions, let $v=T^4(-e_1)=(1,1,3,4)$. Since
$v_i e_i=v+\sum_{j\ne i}v_j(-e_j)$, subadditivity bounds every
entry of $T^n(e_i)$ from above by $O(\varphi^n)$. The inequality
$T^n(e_i)+T^n(-e_i)\ge0$ gives the other bound.

For $t\ge6$, the pole of $Z_t$ in $Z_0$ has order $a_t\ge3$.
By \eqref{eq:low-slice} below, the coefficient of $Z_0^{-a_t}$
is divisible by $(Z_1Z_3+Z_2^3)^{a_t}$. If $m(Z_t)=0$, the
multivariate Kronecker theorem implies that this power divides
$Z_t$ itself, as explained in Section~\ref{sec:zero}. But
$\det A=16$, so the grading space is zero and
\eqref{eq:ratio-orders} bounds the multiplicity of every factor
of every coordinate by one. This is a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gap}]
Write $S=\{j/k:j\in I\}$ with $I\subset\{1,\ldots,k\}$ and $k\in I$.
If $I=\{k\}$, take $J^4$ alone. Its grading space is zero, so
Theorem~\ref{thm:fixed} gives ratio $1$ in every seed. Its $n$th
iterate contains $Z_{4n+2}$, of positive measure for $n\ge1$.

Otherwise let $b=\min I$. Take one path for each $a\in I$ with
$a>b$, using $q_a=3$ and $\ell_a=a$. We use $G$ itself, which
fixes the central pair.

Adjoin four mutable variables $y_0,\ldots,y_3$ with matrix $A$.
The only connections to the old vertices are given by
$(b_{c^+,y_i})_{i=0}^3=(-1,0,0,1)=\one^{\mathsf T}A$ and skew-symmetry.
Mutation at $y_0$ changes these four entries to $(1,-1,0,0)$.
Thus the cyclic shift restores the enlarged matrix, and the
exchange is $y_4y_0=y_1y_3+x_{c^+}y_2^3$. This loop commutes with
$G$, since neither mutates at $c^+$ and no other old vertex is
adjacent to a new one. The monomial change $Z_i=x_{c^+}y_i$ turns
the new loop into \eqref{eq:shift}.

This gives a connected quiver with $2+4(|S|-1)+4=4|S|+2$
vertices. Since $A$ is invertible, the grading equations at the new vertices
give $h_{y_i}=-h_{c^+}$ for all $i$. Their contributions to the
equation at $c^+$ cancel. Thus every old grading extends uniquely,
and the $Z_i$ all have weight zero. Compose $G$ with $4b$ steps
of the new loop. In the new coordinates the resulting map is the
product of $G$ and $J^{4b}$. Its grading action is that of $G$,
and its quotient map is the product of the identity and $J^{4b}$.
Since $\lambda_3=\varphi^4$, Lemma~\ref{lem:shift} gives
\[ \delta_q=\lambda_3^b,\qquad \delta=\lambda_3^k. \]
Theorem~\ref{thm:fixed} and the preceding computation of the
grading action exclude every ratio outside $S$.

In the initial cluster and in each $S_{j_a}$ the change to $Z_i$
preserves Haar measure. Since $x_{c^+}$ is fixed, the largest
measure among the new coordinates equals the corresponding maximum
for $J^{4bn}$. This is positive for $n\ge1$ by Lemma~\ref{lem:shift}
and is $\asymp\lambda_3^{bn}$ for large $n$ by
Corollary~\ref{cor:q-dominant} applied to $J$.

In the initial cluster all the old coordinates have measure zero,
giving the ratio $b/k$. In $S_{j_a}$ the largest measure among the
old coordinates is $V_3(an)$ by Lemma~\ref{lem:edge}. Since $a>b$,
the ratio there is $a/k$.
\end{proof}

\begin{example}\label{ex:irrational}
Take just one path with $q=4$ and $\ell=1$ and use four steps
of the new loop. The resulting rank-ten map has
$\delta_q=\lambda_3$ and $\delta=\lambda_4$. The initial cluster
and the mutation at the leaf give the two ratios
\[ \frac{\log\lambda_3}{\log\lambda_4} =\frac{\log((3+\sqrt5)/2)}{\log(2+\sqrt3)} \qquad\text{and}\qquad 1. \]
There are no others, since $\lambda_4$ is the only eigenvalue
of the grading action greater than one. The first ratio is
irrational. Otherwise positive powers of $\lambda_3$ and
$\lambda_4$ would coincide in $\Q(\sqrt5)\cap\Q(\sqrt3)=\Q$.
But conjugation in either quadratic field sends each such power
to its reciprocal.
\end{example}

\section{Degree, coefficient size and multiplicity}\label{sec:estimates}

The degree of a cluster variable bounds the size of its exponents.
To bound its coefficients in terms of its Mahler measure, we also
need to control the multiplicities of its factors.

For a nonzero Laurent polynomial $P=\sum_\alpha P_\alpha x^\alpha$,
let $\supp P=\{\alpha:P_\alpha\ne0\}$ and
$\|P\|_1=\sum_\alpha|P_\alpha|$. The \emph{width} in $x_i$ is the
difference between the largest and smallest $i$th exponents in
$\supp P$. We denote the sum of these widths by $U(P)$. Widths
add under multiplication. We write $\one$ for the vector of ones,
$e_i$ for the $i$th coordinate vector, and $\Lip$ for the Lipschitz
constant of a map. Unless specified otherwise we use Euclidean
norms and their operator norms.

\subsection{Tropical mutation and poles}
For the use of tropical recurrences to compute denominator vectors
in periodic quivers, see Fordy and Hone \cite[Proposition~3.2]{FH}.
A related degree formula for homogeneous quadratic Laurent
recurrences appears in Can \cite[Theorem~1]{Can}.
For $v\in\R^d$, \emph{tropical mutation} at $k$ fixes the other
coordinates and replaces $v_k$ by
\begin{equation}\label{eq:trop} -v_k+\max\left\{\sum_i[b_{ik}]_+v_i,\ \sum_i[-b_{ik}]_+v_i\right\}. \end{equation}
For a mutation sequence with output cluster $X$, let $T_X$ be
the composition of these maps, including any final permutation.
This is a positively homogeneous piecewise linear homeomorphism.
Both $T_X$ and its inverse are Lipschitz. We also use $T_G$ or
$T_w$ when the cluster is specified by a map $G$ or a word $w$.

\begin{lemma}\label{lem:axes}
For each $j$, the function $v\mapsto T_X(v)_j$ is the support
function of the Newton polytope of $X_j$, hence subadditive. We have
\begin{align}
 \deg[1:X_1:\cdots:X_d]
 &=\max(0,\max_j T_X(\one)_j)
     +\sum_i\max(0,\max_j T_X(-e_i)_j) \label{eq:degree}\\
 &\asymp_d \max_{i,j,\,\sigma=\pm1}|T_X(\sigma e_i)_j|. \notag
\end{align}
Every entry of $T_X(-e_i)$ is at least $-1$, and entry $j$ is
negative precisely when $X_j=x_i$.
\end{lemma}

\begin{proof}
Evaluate at $x_i=\exp(tv_i)$ and take logarithms divided by $t$.
As $t\to+\infty$, the exchange relations give \eqref{eq:trop},
while positivity gives
$T_X(v)_j=\max_{\alpha\in\supp X_j}\alpha\cdot v$.
This is the support function of the convex hull of $\supp X_j$.
Clearing the least common monomial denominator and homogenizing
gives \eqref{eq:degree}. The values at $\pm e_i$ give the two
extreme exponents of $x_i$ up to sign. Their absolute values are
bounded by the degree and their maximum bounds the degree up to
a factor $2d$. Finally $T_X(-e_i)_j$ is the $i$th entry of the
denominator vector of $X_j$. For noninitial variables the entries
are nonnegative by Cao and Li \cite[Theorem~6.3]{CL}. For initial
variables the assertion is immediate.
\end{proof}

Write $A_i(P)$ for the coefficient of the lowest power of $x_i$
in a nonzero Laurent polynomial $P$. If a cluster variable $Q$
has a pole of order $b>0$ in $x_i$, then
\begin{equation}\label{eq:low-slice} E_i^b\mid A_i(Q)\quad\text{in }\Z[x_k^{\pm1}:k\ne i]. \end{equation}
Indeed, after substituting $x_i=E_i/x_i'$, the coefficient of
$(x_i')^b$ is $A_i(Q)/E_i^b$. The Laurent phenomenon in the
adjacent cluster gives the divisibility.

\subsection{Comparing degrees at different times}
When the dynamical degree exceeds one, we need a uniform estimate
for the degrees of all earlier iterates in terms of the current
degree. We deduce it from Xie's recursive inequality.

\begin{lemma}\label{lem:backward}
Let $G$ be a birational self-map of $\mathbb P^a$ over $\C$,
$A_n=\deg G^n$, and $\lambda=\lim A_n^{1/n}>1$.
For every $1<\theta<\lambda$ we have
\[ A_j\ll_{G,\theta}\theta^{j-n}A_n\qquad(0\le j\le n). \]
In particular $\sum_{j=0}^n A_j\ll_G A_n$.
\end{lemma}

\begin{proof}
Write $\lambda_i$ for the $i$th dynamical degree, the exponential
growth rate of the degrees of the inverse images of general linear
subspaces of codimension $i$. Thus $\lambda_0=1$ and
$\lambda_1=\lambda$. By log-concavity \cite[p.~819]{DN},
$\mu_i=\lambda_i/\lambda_{i-1}$ decreases weakly with $i$.
Let $\mu_{a+1}=0$, $s=\max\{i:\mu_i=\lambda\}$ and
$\nu=\mu_{s+1}<\lambda$. Increasing $\theta$ strengthens the claim,
so we can choose $\theta$ and $\epsilon$ with
$\max(1,\sqrt{\lambda\nu})<\theta<\epsilon\lambda<\lambda$.

On a resolution of the graph of $z\mapsto(z,Gz,\ldots,G^{2m}z)$,
let $L_j$ be the pullback of the hyperplane class under projection
to time $j$. By \cite[Theorem~3.7 and Remark~3.8]{Xie}, applied
with $i=s$, the class
$L_{2m}+(\lambda\nu)^m L_0-(\epsilon\lambda)^m L_m$
is big for all sufficiently large $m$. For $k\ge0$ the projection
from the orbit graph through time $k+2m$ to its last $2m+1$
coordinates is birational. On a common resolution the pullback
of this class is big and has nonnegative intersection with
$L_0^{a-1}$. Since $L_j\cdot L_0^{a-1}=A_j$, we obtain
\[ A_{k+2m}+(\lambda\nu)^m A_k\ge(\epsilon\lambda)^m A_{k+m}. \]

Fix $m$ so large that
$(\epsilon\lambda)^m-(\lambda\nu/\theta)^m\ge\theta^m$.
Submultiplicativity gives $A_m\ge\lambda^m$.
The recurrence now gives $A_{(\ell+1)m}\ge\theta^m A_{\ell m}$
by induction. For arbitrary $j\le n$, submultiplicativity also
gives $A_j\ll_m A_{m\lfloor j/m\rfloor}$ and
$A_{m\lceil n/m\rceil}\ll_m A_n$. The estimate follows by comparing
these two multiples of $m$.
\end{proof}

\subsection{An upper bound for the height}
We define the \emph{coefficient height} of a rational map over
$\Q$ using a homogeneous polynomial tuple with integer coefficients,
no common nonconstant factor and joint content one. It is the
maximum of $\log\|P\|_1$ over its nonzero entries $P$.

\begin{lemma}\label{lem:height}
Let $G$ be a birational self-map of $\mathbb P^a$ over $\Q$
and $A_n=\deg G^n$. Its iterates have coefficient heights
$h_n\ll_G1+\sum_{j<n}A_j$. For a cluster map $F$ and fixed
clusters $u,y$ we have
\begin{equation}\label{eq:upper} 0\le M_n(u;y)\ll_{u,y,F}1+\sum_{j<n}D_j . \end{equation}
In particular $M_n(u;y)\ll_{u,y,F}D_n$ if $\delta>1$.
\end{lemma}

\begin{proof}
We use Mahler's coefficient inequality \cite[(4)]{Mahler}.
After multiplying by a monomial to make the minimum exponent in
each variable zero, it reads
\begin{equation}\label{eq:coeff} \log\|P\|_1\le m(P)+U(P)\log 2 . \end{equation}
Substitute the tuple for $G$ into that for $G^n$. Before cancellation,
the logarithm of each coefficient norm is at most $h_n+A_nh_1$.
Cancelling a common integral factor can only decrease the Mahler
measure of each entry. The sum of the widths of a remaining entry
is at most $(a+1)A_n A_1$. By \eqref{eq:coeff} we therefore have
$h_{n+1}\le h_n+C_G A_n$ for a constant $C_G$, as required.

The same substitution argument bounds the height after fixed
birational changes of input and output over $\Q$ by
$O(1+h_n+A_n)$. Also $A_n\le A_1 A_{n-1}$ for $n\ge1$.
After dehomogenizing, the measure of a rational coordinate is
the difference of the measures of two integral polynomials.
The denominator has nonnegative measure, and the numerator has
measure at most the logarithm of its coefficient norm. This gives
\eqref{eq:upper}, and Lemma~\ref{lem:backward} gives the last assertion.
\end{proof}

\subsection{Vanishing and lower bounds for Mahler measure}\label{sec:zero}
By the \emph{multivariate Kronecker theorem} \cite{Boyd}, an integral
Laurent polynomial of measure zero is a signed monomial times
a product of cyclotomic polynomials evaluated at nonconstant
monomials. We use three consequences. First, every such polynomial
that is not a unit has a zero on the unit torus. Second, if
$P(\one)>0$, then $P(x^{-1})=x^\gamma P(x)$ for some
$\gamma\in\Z^d$, since evaluation at $\one$ fixes the sign.
Third, taking the coefficient of the lowest power of $x_i$ preserves
the multiplicity of each irreducible Laurent factor over $\C$
independent of $x_i$. Indeed, over $\C$ the cyclotomic factors
split into binomials. Each binomial involving $x_i$ has a monomial
as its lowest coefficient, and all other factors are unchanged.

\begin{lemma}\label{lem:raw}
For fixed clusters $u,y$, whenever $M_n(u;y)>0$ we have
$M_n(u;y)\gg_{u,y,F}(1+n)^{-3}$. At such times the difference
between $\log(1+M_n(u;y))$ and $\log M_n(u;y)$ is $O(\log(2+n))$.
\end{lemma}

\begin{proof}
For any integral Laurent polynomial $P$ of positive measure in $d$
variables, the hypersurface bound of Amoroso and David
\cite[p.~342 and Th\'eor\`eme~1.7]{AD} gives
$m(P)\gg_d \bigl(\log(2+U(P))\bigr)^{-3}$.
Indeed, content greater than one contributes at least $\log 2$.
Otherwise choose a primitive irreducible factor over $\Q$ of
positive measure and shift its minimum exponents to zero.
Its degree $\Delta$ is at most $U(P)$. Its zero set in the
torus has normalized height equal to the measure of the factor,
so it is not a union of torsion translates of subtori.
If $r$ is the codimension of its stabilizer, the cited theorem
gives a lower bound proportional to
$(\log((d+1)\Delta))^{-1-2/r}$ for fixed $d$. Since $r\ge1$,
this proves the estimate. By Lemma~\ref{lem:axes} and the fixed
coordinate changes, the widths of the iterated variables are
$O_{u,y}(D_n)$. Now use $D_n\le D_1^n$.
\end{proof}

\subsection{Coefficient bounds with controlled multiplicities}
The polynomial $(1+x)^N$ has measure zero and coefficient norm
$2^N$. The next lemma shows that such a discrepancy requires a
factor of large multiplicity. We use $\E$ and $\Var$ for expectation
and variance with respect to Haar probability on the unit torus.

\begin{lemma}\label{lem:variance}
Let $P$ be a nonzero integral Laurent polynomial and $U=U(P)$.
Let $R$ be the largest multiplicity of an irreducible factor in
$\Q[x_1^{\pm1},\ldots,x_d^{\pm1}]$, or zero if $P$ is a unit there.
Then
\begin{equation}\label{eq:var} \Var(\log|P|)\le 10U\bigl(m(P)+R\log(2+U/R)\bigr), \end{equation}
where the term involving $R$ is understood as zero for $R=0$.
In particular, for a sequence of such polynomials in a fixed number
of variables, if $U=O(N)$, $m(P)=o(N)$ and $R=o(N)$ as $N\to\infty$,
then $\log\|P\|_1=o(N)$.
\end{lemma}

\begin{proof}
We prove \eqref{eq:var} in Appendix~\ref{app:variance}.
Since $t\log(2+C/t)\to0$ as $t\downarrow0$ for every fixed $C>0$,
the hypotheses give
$\E\log^+|P|\le m(P)+\sqrt{\Var(\log|P|)}=o(N)$.
Multiply $P$ by a monomial to make its minimum exponents zero.
On the polydisk of radius $e^{-\epsilon}$, $0<\epsilon\le1$,
subharmonicity in each variable bounds $\log^+|P|$ by its
product Poisson integral. Each Poisson kernel is $O(1/\epsilon)$.
Cauchy's estimates for the coefficients, of which there are at most
$(1+U)^d$, give
\[ \log\|P\|_1\le C_d\epsilon^{-d}\E\log^+|P|+\epsilon U+d\log(1+U). \]
Divide by $N$, take the upper limit for fixed $\epsilon$, and then
let $\epsilon\downarrow0$.
\end{proof}

\begin{lemma}\label{lem:disc}
Let $P$ be a nonzero integral Laurent polynomial of width $w$
in a variable $z$. For $\zeta\in\T$ the multiplicity $b$ of
$z-\zeta$ in $P$ satisfies
\[ b^2\ll w\,\E\log^+|P|\le w\log\|P\|_1. \]
\end{lemma}

\begin{proof}
We may assume $w>0$. Shift the lowest exponent of $z$ to zero,
and let $a_0,a_w$ be the constant and leading coefficients in
$z$. For almost all values of the other variables on the unit torus
these coefficients are nonzero. Apply Soundararajan's form of the
Erd\H{o}s--Tur\'an inequality \cite[Theorem~2]{Sound} to the monic
polynomial $P/a_w$ on each such circle. Letting an arc about $\zeta$
shrink to a point bounds $b$ by the angular discrepancy of the
roots, counted with multiplicity. Thus, with $\E_z$ denoting the
circle mean in $z$,
$b^2\ll w\,\E_z\log^+\frac{|P|}{\sqrt{|a_0a_w|}}$.
For $a=a_0$ or $a_w$, Jensen's formula gives
$\log^+|a|\le\E_z\log^+|P|$, using the reversed polynomial for
$a_w$. Since $m(a)\ge0$, we also have
$\E\log^+(1/|a|)\le\E\log^+|a|$. Integrating the discrepancy bound
now proves the lemma.
\end{proof}

\subsection{Orders of factors modulo gradings}\label{sec:valuations}

For a seed $(X,C)$ write $C=(C_{ij})$ and $H_C=\ker C^{\mathsf T}$
over $\R$. Recall the mutation rule for gradings
\cite[\S3]{Grabowski}. If $h\in H_C$, rescaling $X_i$ by $t^{h_i}$
for $t>0$ gives both terms of each exchange the same weight.
Mutation at $k$ therefore transports $h$ to
\begin{equation}\label{eq:grading} (R_k h)_i=h_i\quad(i\ne k),\qquad (R_k h)_k=-h_k+\sum_i[C_{ik}]_+h_i . \end{equation}
Substitution into the matrix mutation rule, using
$\sum_i[C_{ik}]_+h_i=\sum_i[-C_{ik}]_+h_i$, gives
$R_k h\in H_{\mu_k C}$. The reverse mutation inverts $R_k$ on
these spaces. Thus transport gives an isomorphism of the integral
lattices and agrees with tropical mutation on $H_C$. For a loop
based at $B$, the composition on $H=H_B$ is the map $K$ of
Theorem~\ref{thm:fixed}.

By a \emph{geometric Laurent prime} we mean an irreducible element
$p$ of $\C[x_1^{\pm1},\ldots,x_d^{\pm1}]$, up to a unit. We write
$\ord_p$ for the order of vanishing along $p=0$. The residue of a
function of order zero is its restriction to the generic point of
this divisor. For the current seed $(X,C)$ write
$Z_j=\prod_i X_i^{C_{ij}}$ for the ratio of the two exchange
monomials at $j$.

\begin{proposition}\label{prop:valuation}
Fix a geometric Laurent prime $p$ in the input variables. Along
any mutation sequence we can decompose the orders at each seed as
\begin{equation}\label{eq:remainder} v=(\ord_p X_i)_i=h+c,\qquad h\in H_C,\qquad 0\le c_i\le1. \end{equation}
Initially $h=c=0$. At a mutation at $k$ the new grading has the
form $h'=R_kh+z$, where $z\in H_{\mu_k C}$ and $0\le z_i\le1$.
The columns indexed by $c_i>0$ are nonzero and positively
proportional. Each corresponding $Z_i$ has order zero and
residue $-1$. For every nontrivial character $X^\beta$ of order
zero with constant nonzero residue $\zeta$, we have
$\ord_p(X^\beta-\zeta)=1$.

In particular, for every character of the quotient torus,
\begin{equation}\label{eq:ratio-orders} |\ord_p X^\beta|\le\|\beta\|_1\qquad(\beta\in H_C^\perp\cap\Z^d). \end{equation}
For the coordinates of $F^n$, we can choose the decompositions
$v_{p,n}=h_{p,n}+c_{p,n}$ so that
\begin{equation}\label{eq:order-rec} h_{p,n+1}=K h_{p,n}+\eta_{p,n},\qquad \|\eta_{p,n}\|_2\le C_F , \end{equation}
with a computable constant $C_F$ independent of $p$ and $n$.
\end{proposition}

\begin{proof}
We first show why cancellation in an exchange can add at most one
to the order. The exchange formula preserves $\bigwedge_i d\log X_i$
up to sign, so this form is regular and nowhere zero on the input
torus. Choose a local equation $s=0$ at a general smooth point of
the divisor of $p$. Each $d\log X_i$ is a constant multiple of
$ds/s$ plus a regular form. Suppose $X^\beta=\zeta+s^e a$ with
$\beta\ne0$, $\zeta\in\C^*$ constant, $e>0$ and $a$ a local unit.
In $d\log X^\beta$ the coefficient of $ds$ is $O(s^{e-1})$ and the
tangential coefficients are $O(s^e)$. Complete $\beta$ to a basis
over $\Q$ using coordinate exponents. The wedge of the corresponding
logarithmic differentials is a nonzero constant multiple of the
volume form. Since at most one factor can contribute $ds$, its
order is at least $e-1$. Thus $e=1$. The same argument with two
independent exponents having constant nonzero residues would give
order at least one. Consequently any two such exponents are
proportional.

Suppose \eqref{eq:remainder} holds, with the asserted column and
residue properties on $I=\{i:c_i>0\}$. In the exchange at $k$,
the two monomials have equal $h$-weight. The rows indexed by $I$
are positively proportional by skew-symmetrizability, so at least
one of the two monomials has $c$-weight zero. The order of the
sum exceeds the smaller order by $\epsilon_k=1$ if $Z_k$ has order
zero and residue $-1$, and by $\epsilon_k=0$ otherwise. This follows
from the differential calculation, with a zero column contributing
the constant $2$.

Subtracting $R_k h$ from the new vector of orders gives a vector
$\widetilde c$ with $\widetilde c_k=\epsilon_k-c_k$ and
$\widetilde c_i=c_i$ for $i\ne k$. All entries lie in $[0,1]$,
since $c_k>0$ implies $\epsilon_k=1$.

We check the columns indexed by $\widetilde c_i>0$. If $I$ is
nonempty and column $k$ is not proportional to the columns in $I$,
the differential argument gives $\epsilon_k=0$. The columns in $I$
remain positively proportional under mutation. For $i\in I$ adjacent
to $k$, the sign of $\ord_p Z_k=\sum_l c_l C_{lk}$ is opposite
to that of $C_{ki}$. Hence the exchange formula
$Z'_i=Z_i(1+Z_k^{-\operatorname{sgn}(C_{ki})})^{-C_{ki}}$
preserves the residue of $Z_i$. Nonadjacent indices have unchanged
ratios. If column $k$ is proportional to the columns in $I$, all
other indices in $I$ are nonadjacent to $k$. Their columns stay
fixed, while column $k$ changes sign and $Z'_k=Z_k^{-1}$.
Thus any index $k$ with $\widetilde c_k>0$ has the required residue,
also when $I$ was empty.

The nonzero entries of $\widetilde c$ may now correspond to columns
pointing in opposite directions. For each such pair the two rows
are negatively proportional. Hence there is a nonnegative vector
in $H_{\mu_k C}$ supported exactly on that pair. Subtract the largest
multiple that keeps $\widetilde c$ nonnegative. This removes at least
one index from its support. Repeating the operation leaves only
positively proportional columns. The sum $z$ of the vectors
subtracted is bounded entrywise by $\widetilde c$. Adding $z$ to
$R_k h$ proves the induction.

Pairing \eqref{eq:remainder} with $\beta$ gives \eqref{eq:ratio-orders}.
For \eqref{eq:order-rec}, each correction $z$ has norm at most
$\sqrt d$. Transport it through the remaining mutations in the loop
and sum the resulting errors. We may take $C_F$ to be $\sqrt d$
times the sum, over the mutation steps, of upper bounds for the
operator norms of these remaining compositions. Permutations
preserve the norm.
\end{proof}

\subsection{Two examples from Hone}
The following bounds apply to the individual terms of the two
recurrences studied numerically in \cite[Figures~2 and~3]{Hone}.
We start a recurrence of order $d$ with independent variables
$X_0,\ldots,X_{d-1}$ and take the measure in this cluster.

\begin{proposition}\label{prop:recurrences}
For the rank-two recurrence and the Markoff recurrence, respectively,
we have the following estimates as $n\to\infty$.
\[
\begin{array}{lll}
 X_{n+2}X_n=1+X_{n+1}^q,\quad q\in\Z,\ q\ge3
   &\quad m(X_n)\asymp\alpha^n,
   &\alpha=(q+\sqrt{q^2-4})/2,\\[2pt]
 X_{n+3}X_n=X_{n+1}^2+X_{n+2}^2
   &\quad m(X_n)\asymp\varphi^n,
   &\varphi=(1+\sqrt5)/2 .
\end{array}
\]
\end{proposition}

\begin{proof}
The quivers are a pair of vertices joined by $q$ arrows and a
cyclic triangle with two arrows on each side. Mutation at the
first vertex followed by a cyclic shift restores the matrix up
to sign. Thus two successive shifts give a mutation loop.

Write $\xi=\alpha$ or $\varphi$, respectively. Starting with
$-1$ in the first position and zeros elsewhere, the tropical
recurrence gives
\[ (-1,0,1,q,\ldots)\qquad\text{or}\qquad(-1,0,0,1,2,4,7,\ldots). \]
In the first case the positive terms satisfy
$a_{n+2}=qa_{n+1}-a_n$. In the second case the sequence increases
from the first positive term on, and $a_{n+3}=2a_{n+2}-a_n$
makes the successive differences a Fibonacci sequence.
Thus the pole order of $X_n$ in $X_0$ is $\asymp\xi^n$.
Starting with $-1$ at another position merely delays the same
sequence of positive terms. Starting instead at $\one$ gives
$O(\xi^n)$ in rank two and the constant sequence in rank three.
By \eqref{eq:degree} the degree of the cluster starting at $X_n$
is $O(\xi^n)$. Lemma~\ref{lem:height} for the loop of two shifts
gives $m(X_n)\ll\xi^n$ in both parities.

The two grading spaces have dimensions zero and one, respectively.
In either case $K$ has finite order, so \eqref{eq:order-rec}
bounds every factor multiplicity by $O(n+1)$, also after one
additional mutation. If $b$ is the pole order in $X_0$, then
\eqref{eq:low-slice} and positivity give $X_n(\one)\ge2^b$.
Were $m(X_n)=o(\xi^n)$ along a subsequence, Lemma~\ref{lem:variance}
would give $\log X_n(\one)=\log\|X_n\|_1=o(\xi^n)$ there,
contradicting the pole estimate.
\end{proof}

\section{Growth on the quotient by the grading torus}\label{sec:quotient}

We first compare the degrees of $F^n$ and $f^n$. The main step in
the proof of Theorem~\ref{thm:fixed} is to show that if $\delta_q>1$,
then $M_n(x;y)$ is at least a constant times $d_n$ for every
sufficiently large $n$. A linear recurrence accounts for any faster
growth.

\subsection{Coordinates and degrees}

We may omit isolated vertices. Mutation preserves isolation in both
directions, and a loop permutes the isolated vertices among themselves.
On these variables, permutations and the exchanges $x_i\mapsto 2/x_i$
generate a finite group, so the degrees and measures are bounded.
Their gradings form a summand on which $K$ has finite order,
and no quotient character involves them. If all vertices are
isolated, the theorem follows at once. Otherwise let $d$ denote
the number of remaining vertices in this section.

Recall that $H=\ker B^{\mathsf T}$ and $L=H^\perp\cap\Z^d$.
Write $r=\operatorname{rank}L$ and $s=d-r$. Since $L$ consists of
all lattice points in $H^\perp$, it is \emph{saturated}, meaning
that $\Z^d/L$ is torsion-free. We can therefore extend a basis
of $L$ to a basis of $\Z^d$. Denote the corresponding characters by
$(q,t)=(q_1,\ldots,q_r,t_1,\ldots,t_s)$. The restrictions of the
$t_i$ form a basis of the character lattice of the grading torus.
We express $K$ in the dual basis of $H\cap\Z^d$. For an integer
matrix $A$ with $s$ columns and a tuple $t$ of length $s$, write
$(t^A)_i=\prod_j t_j^{A_{ij}}$. We multiply tuples componentwise.

In these coordinates the map takes the form
\begin{equation}\label{eq:q-split} F(q,t)=\bigl(f(q),t^K W(q)\bigr), \end{equation}
where $W$ is an $s$-tuple of nonzero rational functions. Indeed, the
grading torus fixes the first $r$ components. By \eqref{eq:grading}
it also fixes the last $s$ components after we divide them by the
corresponding entries of $t^K$. The inverse loop induces the inverse
of $f$, so $f$ is birational. Choosing a basis in the same way for an
observation cluster $y$, we can write the change from $x$ to $y$ as
$(q,t)\longmapsto \bigl(g_y(q),t^{R_y}W_y(q)\bigr)$.
Here $g_y$ is birational, $R_y$ represents the transport of gradings
and is invertible over $\Z$, and $W_y$ is again a tuple of rational
functions. Changing the seed in which we write the loop thus conjugates
$f$ by $g_y$ and $K$ by $R_y$.

For any fixed matrix norm we have
\begin{equation}\label{eq:q-degrees}
 d_n+\|K^n\|\ll D_n
 \ll d_n+\|K^n\|+\sum_{j=0}^{n-1}\|K^{n-1-j}\|d_j ,
\end{equation}
where we omit the terms involving $K$ if $s=0$. Fixed monomial
changes of coordinates affect the degree by at most a constant
factor. In $(q,t)$ coordinates the first $r$ components of the
iterate give $f^n$, and the last $s$ are
\[ t^{K^n}\prod_{j=0}^{n-1}\bigl(W(f^j(q))\bigr)^{K^{n-1-j}}. \]
For generic $q$, the latter are monomials in $t$ up to nonzero
scalars, so their degrees bound the absolute values of the entries
of $K^n$. This proves the lower bound. For the upper bound, each
component of $W\circ f^j$ has degree $O(d_j)$. The degree of a
product of rational functions is at most the sum of their degrees,
and inversion preserves degree. Summing over the coordinates proves
\eqref{eq:q-degrees}.

For $\theta>\max\{\delta_q,\rho(K)\}$, both $d_j$ and $\|K^j\|$
are $O_\theta(\theta^j)$, so the sum in \eqref{eq:q-degrees} is
$O_\theta(n\theta^n)$. Taking $n$th roots and letting $\theta$
decrease to the larger of the two rates gives
\begin{equation}\label{eq:q-rate} \delta=\max\{\delta_q,\rho(K)\}. \end{equation}
This is a special case of the product formula for dynamical degrees
of Dinh and Nguy\^en \cite[Theorem~1.1]{DN}. On a general fiber of
the projection to $q$, the action of $F^n$ in the $t$-coordinates
is monomial with exponent matrix $K^n$, up to nonzero constants.
For the degree growth of monomial maps see also
Hasselblatt and Propp \cite[Theorem~6.2]{HP}.

\subsection{Reduced quotient coordinates}\label{sec:reduced}

By a \emph{rational Laurent prime} we mean an irreducible
element of $\Q[x_1^{\pm1},\ldots,x_d^{\pm1}]$. We choose a primitive
integral representative, unique up to sign and a monomial.

We write each coordinate of $f^n$ as $A/C$, where the integral
polynomials $A,C$ in $q$ are relatively prime over $\Z$. Thus the
minimum exponent of each variable in $\supp A\cup\supp C$ is zero.
Let $\mathcal R_n$ be the set of these reduced numerators and
denominators. We may also view them as Laurent polynomials in $x$.
The unimodular change to $(q,t)$ preserves Haar measure, and
adjoining the Laurent variables $t$ preserves primality.

\begin{proposition}\label{prop:q-lower}
If $\delta_q>1$, then for every fixed observation cluster $y$ and
all sufficiently large $n$,
\[ \max_{P\in\mathcal R_n} m(P)\asymp d_n,\qquad M_n(x;y)\gg_y d_n. \]
\end{proposition}

\begin{proof}[Proof of the upper bound]
Take a reduced integral homogeneous tuple for
$f^n$ and dehomogenize it. By Lemmas~\ref{lem:height}
and~\ref{lem:backward} the logarithms of its coefficient norms are
$O(d_n)$. Cancelling common integral factors in any coordinate
fraction can only decrease the measures of its numerator and
denominator.
\end{proof}

We prove both lower bounds by contradiction. If either maximum is
$o(d_n)$ along a subsequence, we first show that
$\log\|P\|_1=o(d_n)$ for every $P\in\mathcal R_n$. The estimate
persists when we replace $n$ by $n+\ell$ for any fixed $\ell\ge1$.
We then substitute $F^\ell$ into the reduced fractions for $f^n$.
Comparing the resulting expressions with the reduced fractions for
$f^{n+\ell}$ will bound $d_{n+\ell}/d_n$ independently of $\ell$.

We need two facts about reduced numerators and denominators. Both
also hold for $g_y\circ f^n$. First, each polynomial is primitive.
Indeed, in a component with at least two vertices every
cluster variable is \emph{primitive} in the Laurent ring over $\Z$,
meaning that its coefficients have greatest common divisor one. Modulo any prime number each mutation is still birational,
since its two exchange monomials are distinct and the reverse
mutation is its inverse. Thus each cluster variable remains nonzero
in the rational function field after reduction. A quotient character
is a product of integer powers of cluster variables, so Gauss's lemma
gives the asserted primitivity after cancellation.

Second, let $y^\beta$ be a quotient character in the $y$-coordinates.
By \eqref{eq:ratio-orders}, every geometric Laurent prime $p$ in $x$
satisfies $|\ord_p(y^\beta\circ F^n)|\le\|\beta\|_1$. Applying this
to the basis characters bounds the factor multiplicities uniformly
in $n$. The exponents in the reduced numerators and denominators
are $O_y(d_n)$, since the degree of $g_y\circ f^n$
is $O_y(d_n)$ and the substitution from $q$ to $x$ acts on exponents
by a fixed integral matrix.

\begin{lemma}\label{lem:q-small}
Suppose that along a subsequence with $N=d_n\to\infty$ either
$M_n(x;y)=o(N)$ for some fixed $y$ or
$\max_{P\in\mathcal R_n}m(P)=o(N)$. Then for each fixed integer
$j\ge0$ we have $\log\|P\|_1=o(N)$ for all $P\in\mathcal R_{n+j}$.
\end{lemma}

\begin{proof}
In the first case each reduced numerator and denominator of
$g_y\circ f^n$ has measure $o(N)$. Indeed, the positive and negative
parts of each exponent vector $\beta$ give two products of observed
cluster variables, each of measure $o(N)$, and cancellation only
decreases these measures. In the second case we already have this
bound for $f^n$, so we take $g_y$ to be the identity. In either
case Lemma~\ref{lem:variance} and the bounds on exponents and
multiplicities give $\log\|P\|_1=o(N)$ for these numerators and
denominators.

To obtain $f^{n+j}$ we compose on the left with $f^j\circ g_y^{-1}$.
Clearing denominators gives integral polynomials whose coefficient
norms still have logarithms $o(N)$, since this substitution involves
only a fixed number of sums and products. After cancellation the
measures are therefore $o(N)$. Since $d_{n+j}\le d_jN$, another
application of Lemma~\ref{lem:variance} proves the claim.
\end{proof}

\subsection{The effect of a fixed substitution}

\begin{proof}[Proof of the lower bounds in Proposition~\ref{prop:q-lower}]
If either bound fails, take a subsequence as in
Lemma~\ref{lem:q-small} with $N=d_n\to\infty$. Fix $\ell\ge1$ and
write $G=F^\ell$. Let $\mathcal P_G$ be the set of rational Laurent
primes dividing some $G_i$. Choose representatives with minimum
exponent zero in each variable. By primitivity, for $\alpha\in\Z^d$
we have
\[ G^\alpha=\pm x^{M\alpha}\prod_{p\in\mathcal P_G}p^{v_p\cdot\alpha}, \qquad v_p=(\ord_p G_i)_i, \]
where $G^\alpha=x^\alpha\circ G$ and the columns of $M$ record
the monomial exponents in the factorizations of the $G_i$.

Consider corresponding reduced fractions $A/C$ and $A'/C'$ of
$f^n$ and $f^{n+\ell}$, expressed in $x$. We have
\begin{equation}\label{eq:q-pair}
 P(G)=\pm x^{\gamma_n}\prod_{p\in\mathcal P_G}p^{k_{p,n}}P',
 \qquad (P,P')=(A,A')\ \text{or}\ (C,C'),
\end{equation}
with the same multiplier in both identities. Indeed, $G$ restricts
to an isomorphism from the open set where all $G_i$ are nonzero
onto the corresponding open set for $G^{-1}$, since both maps
have Laurent coordinates. Thus $A(G)$ and $C(G)$ are coprime
away from $\mathcal P_G$. Their ratio is $A'/C'$, so no other
prime can occur in the multiplier. Its scalar is a sign by
Gauss's lemma, since substitution by $G$ preserves nonvanishing
modulo every prime number. The exponents $\gamma_n,k_{p,n}$ are
$O_\ell(N)$, as the rational function $P(G)/P'$ has degree
$O_\ell(N)$.

Let $S=\supp A\cup\supp C\subset L$. We claim that
\begin{equation}\label{eq:q-width}
 \max_{\alpha\in S}|v_p\cdot\alpha-k_{p,n}|=o_\ell(N)
 \qquad(p\in\mathcal P_G).
\end{equation}
Choose $\alpha_n\in\supp P$ and pass to a further subsequence
on which $\alpha_n/N\to u$, $\gamma_n/N\to\gamma$ and
$k_{p,n}/N\to\tau_p$ for every $p$. It suffices to prove
$v_p\cdot u=\tau_p$, since we can choose maximizing exponents
and pass to a subsequence on which they belong to the same member
of the pair.

For $w\in\R^d$, let $h_P(w)=\max_{\alpha\in\supp P}\alpha\cdot w$.
The mean of $\log|P(e^w z)|$ over $z\in\T^d$, where
$e^w z=(e^{w_i}z_i)_i$, is the \emph{Ronkin function} of $P$ at $w$
\cite[pp.~482--483]{PR}. This mean is at least $h_P(w)$.
Indeed, choose a vertex of the Newton polytope maximizing
$\alpha\cdot w$ and a primitive integral linear
functional exposing this vertex alone. After a unimodular change of
angles the corresponding term is the unique leading term in one
variable. Its modulus is at least $e^{h_P(w)}$ by integrality,
so Jensen's formula gives the assertion. The pointwise upper bound
is $h_P(w)+\log\|P\|_1$. Comparing the positive and negative parts
of the difference gives
\begin{equation}\label{eq:q-radial}
 \int_{\T^d}\big|\log|P(e^w z)|-h_P(w)\big|\,d\mu(z)
 \le 2\log\|P\|_1=o(N).
\end{equation}

Write $l(\xi)=(\log|\xi_i|)_i$. Take any $\xi\in(\C^*)^d$ with
all $G_i(\xi)\ne0$, and let $w=l(G(\xi))$. For each sufficiently
small complex neighborhood $\mathcal U$ of $\xi$, the image
$G(\mathcal U)$ contains a relatively open neighborhood of
$G(\xi)$ on $e^w\T^d$. Its angular measure is positive and
independent of $n$. By \eqref{eq:q-radial} some $\xi_n\in\mathcal U$
maps into this neighborhood with
\[ \log|P(G(\xi_n))|\ge\alpha_n\cdot w-o_{\mathcal U}(N). \]
On the other hand, Lemma~\ref{lem:q-small} and the bound on the
exponents of $P'$ give
$\log|P'(\xi_n)|\le o(N)+C_\ell N\|l(\xi_n)\|$.
Use \eqref{eq:q-pair} and divide by $N$. Taking the upper limit
on the right over $\mathcal U$ and then shrinking $\mathcal U$
to $\xi$ gives
\[ u\cdot w\le\gamma\cdot l(\xi)+\sum_p\tau_p\log|p(\xi)| +C_\ell\|l(\xi)\|. \]
Expanding $w$ by the factorizations of the $G_i$, we obtain
\[ \sum_p(v_p\cdot u-\tau_p)\log|p(\xi)| \le(\gamma-Mu)\cdot l(\xi)+C_\ell\|l(\xi)\|. \]

As $\xi$ approaches a general point of $p=0$ in the complex torus,
only $\log|p(\xi)|$ becomes unbounded. Thus every coefficient on
the left is nonnegative. On the unit torus the right side vanishes.
Since $m(p)\ge0$, integration shows that the left side vanishes
almost everywhere and that every prime with a positive coefficient
has measure zero. Such a prime has a zero on the unit torus by
the multivariate Kronecker theorem. Near that zero the sum would
be strictly negative on a set of positive measure, since the
other logarithms are bounded above. This proves \eqref{eq:q-width}.

Choose $\alpha_0\in S$. For $\beta=\alpha-\alpha_0$ with $\alpha\in S$
we now have $\|\beta\|_1\le C N$ independently of $\ell$ and
$v_p\cdot\beta=o_\ell(N)$ uniformly in $\alpha$. To bound $M\beta$,
express the variables in the neighboring cluster $\mu_i x$. There
$x_i=E_i/x'_i$, and $E_i$ has a simple geometric Laurent factor,
since up to a monomial it is $1+z^a$ in a primitive character $z$
with $a>0$. Write $\nu_i$ for the order along such a factor.
Then $\nu_i(x^\eta)=\eta_i$. Applying \eqref{eq:ratio-orders}
from this neighbor back to $x$ and then along $G$ gives
\begin{equation}\label{eq:neighbor-order}
 |(M\beta)_i|\le|\nu_i(G^\beta)|+
    \sum_p|\nu_i(p)|\,|v_p\cdot\beta|
 \le\|\beta\|_1+o_\ell(N).
\end{equation}

Divide both $A(G)$ and $C(G)$ by $G^{\alpha_0}$. The terms are now
scalar multiples of $G^\beta$. We can clear their prime denominators
simultaneously with powers $o_\ell(N)$ of the finitely many $p$.
All resulting Laurent exponents are bounded by $CN+o_\ell(N)$
in each variable. Change back to $(q,t)$, specialize $t$ at a
generic point and clear monomial denominators. Since the basis
is fixed, summing the coordinate degrees gives
\begin{equation}\label{eq:q-impossible} d_{n+\ell}\le C_0 d_n+o_\ell(d_n), \end{equation}
with $C_0$ independent of $\ell$.

Choose $1<\theta<\delta_q$. Lemma~\ref{lem:backward} gives
$d_{n+\ell}\ge c\theta^\ell d_n$ for a constant $c>0$ independent
of $n,\ell$. Fix $\ell$ with $c\theta^\ell>C_0$ and let $n$ tend to
infinity along the subsequence. This contradicts \eqref{eq:q-impossible}.
\end{proof}

\subsection{Changing the observation cluster}

For each $R\in\Q(q)^\times$ and
$\varepsilon>0$ we have
\begin{equation}\label{eq:q-forcing}
 |m(R\circ f^n)|\ll_R 1+\sum_{j<n}d_j
        \ll_{R,\varepsilon}(\delta_q+\varepsilon)^n .
\end{equation}
Here we integrate in the $q$-variables, or equivalently in $x$ after
monomial substitution. Homogenize $R$ as a ratio of integral forms
of the same degree and evaluate both on a reduced integral
homogeneous tuple for $f^n$. Neither vanishes identically, by
birationality. By Lemma~\ref{lem:height}, the logarithms of their
coefficient norms after dehomogenization are $O_R(1+\sum_{j<n}d_j)$.
Their measures lie between zero and this bound, proving the first
inequality. The second follows from $d_j^{1/j}\to\delta_q$.

For a tuple $Y$ write $\mathbf m(Y)=(m_x(Y_i))_i$. Let
$u_n=\mathbf m(t\circ F^n)$. In the character basis for $y$ the
vector of measures has coordinates
\[ \bigl(\mathbf m(g_y\circ f^n),\,R_y u_n+\mathbf m(W_y\circ f^n)\bigr). \]
Thus, up to an error $O_y(1+\sum_{j<n}d_j)$, it is $(0,R_yu_n)$.
Since all changes of basis are invertible and the original measures
are nonnegative, we obtain the following comparison.

\begin{corollary}\label{cor:transfer}
For any two fixed observation clusters $y,z$,
\[ M_n(x;y)\ll_{y,z} M_n(x;z)+1+\sum_{j<n}d_j . \]
If $\delta_q>1$, then $M_n(x;y)\asymp_{y,z} M_n(x;z)$ for all
large $n$. If $\delta>1$ and $M_n(x;y)=o(D_n)$ along a subsequence,
then $M_n(x;z)=o(D_n)$ along the same subsequence.
\end{corollary}

\begin{proof}
The first inequality follows from the preceding calculation.
If $\delta_q>1$, Lemma~\ref{lem:backward}
and Proposition~\ref{prop:q-lower} bound the error by a constant
times either maximum. If $\delta_q=1<\delta$, the error is $o(D_n)$.
\end{proof}

\begin{corollary}\label{cor:q-dominant}
If $\delta_q>1$ and $\rho(K)<\delta_q$, then
$M_n(x;y)\asymp_y D_n\asymp d_n$ for each fixed observation
cluster $y$ and all sufficiently large $n$.
\end{corollary}

\begin{proof}
Choose $\max(1,\rho(K))<\theta<\delta_q$. Lemma~\ref{lem:backward}
gives $d_j\ll\theta^{j-n}d_n$ for $0\le j\le n$. Since
$\sum_{a\ge0}\|K^a\|\theta^{-a}<\infty$, \eqref{eq:q-degrees}
yields $D_n\asymp d_n$. Lemma~\ref{lem:height} gives the upper
bound for $M_n(x;y)$ and Proposition~\ref{prop:q-lower} the lower
bound.
\end{proof}

\subsection{The first occurrence of a factor}\label{sec:first}

Viallet \cite[\S2]{Viallet} used proper transforms of divisors to
study the factorization of iterated birational maps. For a cluster
map the Laurent phenomenon in both directions lets us trace every
factor back to its first occurrence and follow its multiplicity
thereafter.

For a rational Laurent prime $p$ let
\[ v_{p,n}=\bigl(\ord_p(F^n)_i\bigr)_{i=1}^d,\qquad \mathcal P=\{p:v_{p,1}\ne0\}. \]
The set $\mathcal P$ is finite. All entries of $v_{p,n}$ are
nonnegative. Proposition~\ref{prop:valuation} applies to $v_{p,n}$
by taking any geometric component of $p=0$, since the components
are conjugate and have multiplicity one.

Every prime that occurs in an iterate is, up to a monomial, a
Laurent polynomial in $q$. Indeed, each coordinate of $F^n$ is
homogeneous for the grading torus. In the coordinates $(q,t)$
it is a monomial in $t$ times a Laurent polynomial in $q$, and
adjoining $t$ preserves primality. We identify such primes with
their representatives in $\Q[q^{\pm1}]$.

For each $p\in\mathcal P$ start with $p_0=p$. Given $p_a$, let
$p_{a+1}$ be the unique prime outside $\mathcal P$ dividing
$p_a\circ F$, if one exists. Otherwise the sequence ends. In
geometric terms $p_{a+1}=0$ is the \emph{strict transform} of
$p_a=0$ under the inverse map. Indeed, away from the divisors of
$\mathcal P$ the map $F$ is an isomorphism onto an open subset of
the torus, as in the proof of Proposition~\ref{prop:q-lower}.
A divisor meeting this image pulls back there to a single divisor
with multiplicity one.

\begin{lemma}\label{lem:first}
Each prime occurring in any iterate belongs to exactly one of these
sequences and occurs there only once. For a sequence starting at
$p\in\mathcal P$, the first occurrence of $p_a$ is at time $a+1$,
and
\begin{equation}\label{eq:first}
 v_{p_a,n}=0\quad(0\le n\le a),\qquad
 v_{p_a,a+n}=v_{p,n}\quad(n\ge0).
\end{equation}
Moreover, $m_x(p_a)\ll_p 1+\sum_{j<a}d_j$.
\end{lemma}

\begin{proof}
For any prime outside $\mathcal P$, its generic point maps under
$F$ to the generic point of a unique divisor, and orders are
preserved. Thus $v_{p_{a+1},n+1}=v_{p_a,n}$. This gives
\eqref{eq:first} by induction. Conversely, starting from a prime
that first occurs at time $a+1$, we can apply $F$ at its generic
point $a$ times. The image divisor then belongs to $\mathcal P$.
This recovers the sequence uniquely.

In particular $p_a$ divides the numerator of $p\circ F^a$.
In the quotient coordinates this function is $p\circ f^a$.
The integral numerator before cancellation in the proof of
\eqref{eq:q-forcing} has measure $O_p(1+\sum_{j<a}d_j)$.
Since $p_a$ is primitive, the same bound holds for its measure.
\end{proof}

\subsection{Growth of the orders}

For a fixed observation cluster $y$, let
$v_{p,n}(y)=(\ord_p(y_i\circ F^n))_i$, so that $v_{p,n}(x)=v_{p,n}$.
We use $R_y$ also for the transport from $H$ to the grading space
of $y$ in the original coordinates.

\begin{lemma}\label{lem:order-growth}
For a fixed prime $p$, either $v_{p,n}$ is polynomially bounded
or there are a positive real eigenvalue $\theta>1$ of $K$ and
an integer $k\ge0$ such that
\[ \|v_{p,n}(y)\|\asymp_{p,y} n^k\theta^n \]
for every fixed $y$. In this case the Ces\`aro mean of
$v_{p,n}/(n^k\theta^n)$ converges to a nonzero $\theta$-eigenvector
in $H$ whose transport to every cluster is nonnegative.
\end{lemma}

\begin{proof}
Let $\Pi$ project onto the sum of the generalized eigenspaces of
$K$ with eigenvalues of modulus greater than one, along the other
generalized eigenspaces. Write $K_+$ for the restriction to this sum.
By \eqref{eq:order-rec} the series
\[ a_p=\sum_{j\ge0} K_+^{-j-1}\Pi\eta_{p,j} \]
converges absolutely. The tail after $n$ terms, multiplied by
$K_+^n$, is bounded uniformly in $n$. On the complementary space
the powers of $K$ are $O((1+n)^{d-1})$. Summing the bounded errors
in \eqref{eq:order-rec} and using \eqref{eq:remainder} gives
\[ v_{p,n}(y)=R_y K_+^n a_p+O_y((1+n)^d). \]
Indeed, the fixed sequence from $x$ to $y$ adds only a bounded
error to the transported grading.

If $a_p=0$, this proves the polynomial bound. Otherwise write
$\pi_\lambda$ for the projection onto the generalized
$\lambda$-eigenspace over $\C$. Take $\theta$ largest among
$|\lambda|$ with $\pi_\lambda a_p\ne0$, and $k$ largest with
$(K-\lambda I)^k\pi_\lambda a_p\ne0$ for some $|\lambda|=\theta$.
The binomial expansion gives
\begin{equation}\label{eq:order-expansion}
 \frac{v_{p,n}}{n^k\theta^n}=
 \sum_{|\lambda|=\theta}\left(\frac{\lambda}{\theta}\right)^n
 \frac{(K-\lambda I)^k\pi_\lambda a_p}{k!\,\lambda^k}+o(1).
\end{equation}
Projection onto a space attaining both maxima gives a lower bound
away from zero for the norm. Since $R_y$ is invertible, the same
two-sided estimate holds after transport.

The vectors on the left are nonnegative, so the sum of their
entries is bounded away from zero for large $n$. Their Ces\`aro
mean therefore has nonzero limit. Only the term with
$\lambda=\theta$ can contribute to that limit. It is an
eigenvector, and its transport by $R_y$ is the limit of the
corresponding averages for $y$, again nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The degree formula is \eqref{eq:q-rate}. To determine the
Mahler growth rate, let
\[ \mathcal A=\{p\in\mathcal P:m_x(p_a)>0\text{ for some }a\ge0\}. \]
Among $p\in\mathcal A$ with exponentially growing $v_{p,n}$,
choose the largest pair $(\theta_x,k_x)$ of
Lemma~\ref{lem:order-growth}, comparing first the base and then
the exponent. If there is no such prime, let $(\theta_x,k_x)=(1,0)$.

By Lemma~\ref{lem:first}, the orders of a factor $p_a$ agree,
after a shift, with those of $p$. Thus the same pair would result
if we considered all factors of positive measure in all iterates.
Primitivity and additivity give
\begin{equation}\label{eq:sum-primes}
 \mathbf m(F^n)=\sum_{p\in\mathcal A}
       \ \sum_{\substack{0\le a<n\\p_a\text{ exists}}}
           m_x(p_a)\,v_{p,n-a}.
\end{equation}
For every $\varepsilon>0$, the measures in this sum are
$O_\varepsilon((\delta_q+\varepsilon)^a)$, uniformly over the
finitely many starting primes. Hence
$\limsup_n(1+M_n(x;x))^{1/n}\le\max(\delta_q,\theta_x)$.
Corollary~\ref{cor:transfer} gives the same upper bound for any
$y$. If $\theta_x\le\delta_q$, Proposition~\ref{prop:q-lower} and
nonnegativity give the reverse bound for the lower limit.

Suppose $\theta_x>\delta_q$. Choose $\delta_q+\varepsilon<\theta_x$.
Summing the geometric majorant in \eqref{eq:sum-primes} and using
Corollary~\ref{cor:transfer} gives
$M_n(x;y)\ll_y n^{k_x}\theta_x^n$. Choose a maximizing $p$ and
fix $a$ with $m_x(p_a)>0$. By \eqref{eq:first} and
Lemma~\ref{lem:order-growth}, $\|v_{p_a,n}(y)\|\asymp_y
n^{k_x}\theta_x^n$. The contribution of this one factor gives
the lower bound in every observation cluster. The assertion on
gradings follows from the same lemma. We prove that
$(\theta_x,k_x)$ can be computed in Appendix~\ref{app:algorithm}.
\end{proof}

\section{Recovering degree growth by a change of input}\label{sec:recovery}

The proof has two steps. First we show that the logarithmic
height at $\one$ grows like $D_n$ when $\delta>1$. If the Mahler
measure is much smaller along a subsequence, the coefficient
estimate of Lemma~\ref{lem:variance} forces a factor of large
multiplicity. By Lemma~\ref{lem:first} we need consider only the
factors of the first iterate.

\subsection{Pole orders and degrees}
Let $b_n$ be the largest pole order of a coordinate of $F^n$ along
any of the hyperplanes $x_i=0$.
Let $T$ be the tropical map of $F$. By Lemma~\ref{lem:axes},
$b_n=\max_{i,j}[(T^n(-e_i))_j]_+$. We separate the indices
according to whether the variable ever leaves the initial cluster.
Define
\[ J=\{j:(F^*)^\ell x_j\in\{x_1,\ldots,x_d\}\text{ for every }\ell\ge0\},\qquad I=\{1,\ldots,d\}\setminus J. \]
The pullback $F^*$ permutes the variables indexed by $J$ since it is
injective.

\begin{lemma}\label{lem:active}
If $\delta>1$, then $b_n\asymp D_n$ for all sufficiently large $n$.
\end{lemma}

\begin{proof}
We first consider any cluster map $G$ at $B$ whose $i$th
coordinate is noninitial. Then $G^{-1}(x)$ omits $x_i$, since
otherwise $G_i$ would be an initial variable. The tropical map
of the inverse is $T_G^{-1}$, so Lemma~\ref{lem:axes} gives
$v=T_G^{-1}(-e_i)\ge0$. Since
$(T_G(v))_i=-1$, some monomial in $G_i$ has a negative exponent
in a variable $x_j$ with $v_j>0$. In particular the $j$th coordinate
of $G^{-1}$ is noninitial, so $G(x)$ omits $x_j$. Hence
$s=T_G(-e_j)\ge0$ and $s_i>0$. For any word $W$ starting at $B$,
we apply subadditivity to $s_i e_i=s+\sum_{k\ne i}s_k(-e_k)$ and
obtain the componentwise inequality
\begin{equation}\label{eq:active-axis} s_i T_W(e_i)\le (T_W\circ T_G)(-e_j)+\sum_{k\ne i}s_k T_W(-e_k). \end{equation}

For $i\in I$ choose $G=F^\ell$ with $G_i$ noninitial.
Take $T_W=T^n$ in \eqref{eq:active-axis}. Since $T^n$ commutes
with $T^\ell$, the first term on the right is $T^\ell(T^n(-e_j))$.
Lemma~\ref{lem:axes} gives $\|T^n(-e_k)\|_\infty\le 1+b_n$ for all
$k$. Since $T^\ell$ is Lipschitz and fixes the origin, every
entry of $T^n(e_i)$ is bounded above by a constant times $1+b_n$. Thus every
exponent of $x_i$ in any coordinate of $F^n$ has absolute value
$O(1+b_n)$.

It remains to control the exponents in the variables indexed by
$J$. For vectors $v,w$ that agree on $J$, the support functions
and this exponent bound give
\[ \|T^n(v)-T^n(w)\|_\infty\ll (1+b_n)\|v-w\|_\infty. \]
For each $j\in J$, $T(e_j)$ agrees on $J$ with a coordinate vector
$e_k$ for some $k\in J$. Hence
$\|T^{n+1}(e_j)\|_\infty\le\|T^n(e_k)\|_\infty+O(1+b_n)$.
Iterating this bound and applying Lemma~\ref{lem:axes} gives
$D_n\ll\sum_{a=0}^n(1+b_a)$.
Since $1+b_a\ll D_a$, Lemma~\ref{lem:backward} bounds the sum up
to $n-L$ by $O(\theta^{-L}D_n)$ for some $\theta>1$. Choose $L$
large enough to absorb this contribution into the left side.
For $n-L<a\le n$ we have
$T^a(-e_i)=T^{a-n}(T^n(-e_i))$. The finitely many inverse powers
are Lipschitz and fix the origin, so $b_a\ll_L 1+b_n$.
Thus $D_n\ll1+b_n$. Since $D_n\to\infty$, this proves the lemma.
\end{proof}

\subsection{Height along the orbit of the all-ones point}
For a rational tuple $v$ let its \emph{logarithmic height} be the
logarithm of the largest absolute value of the numerators and
denominators of its entries in lowest terms. Hone
\cite[Proposition~1.9 and Remark~1.10]{Hone} compared the
growth of Mahler measure and height at $\one$ for
maps of recurrence type and suggested an extension to general
cluster maps. For an orbit $(v_n)$ of logarithmic
heights $h(v_n)$, the \emph{Diophantine entropy} is
$\lim_{n\to\infty} n^{-1}\log h(v_n)$ when defined
\cite[Definition~1.2]{Hone}. The divisibility in \eqref{eq:low-slice}
bounds the height from below even when the Mahler measure vanishes.

\begin{corollary}\label{cor:ones}
Suppose $\delta>1$. For any fixed input cluster $u$ and observation
cluster $y$, let $Y_{n,j}$ be the value of $(F^*)^n y_j$ at $u=\one$.
The logarithmic height of this tuple of positive integers satisfies
\[ \log\max_{1\le j\le d}Y_{n,j}\asymp_{u,y}D_n \]
for all sufficiently large $n$. In particular, the orbit of $\one$
has Diophantine entropy $\log\delta$ and attains the supremum over
nonsingular rational orbits for which the entropy exists.
\end{corollary}

\begin{proof}
All the specialized values are positive integers by the Laurent
phenomenon and positivity. First take $u=y=x$
and choose a coordinate $Q$ of $F^n$ with pole order $b_n$ in $x_i$.
By \eqref{eq:low-slice}, $A_i(Q)(\one)$ is a positive integer
divisible by $2^{b_n}$. Positivity gives
$Q(\one)\ge A_i(Q)(\one)\ge2^{b_n}$, so Lemma~\ref{lem:active}
gives the lower bound. For the upper bound, each coordinate $P$
satisfies $\log P(\one)=\log\|P\|_1\le m(P)+U(P)\log 2$
by \eqref{eq:coeff}. Both terms are $O(D_n)$ by
Lemmas~\ref{lem:height} and~\ref{lem:axes}.

The same argument applies in any cluster $u=y$, since conjugation
affects degrees by bounded factors. At positive integers the
absolute value of a fixed Laurent polynomial is bounded by a
constant times a fixed power of the largest argument. Applying
this estimate to the change of cluster from $u$ to $y$ and its
inverse proves the claim. Taking the logarithm of the height and
dividing by $n$ now gives the entropy in the limit.

For a nonsingular rational orbit starting at a point with primitive
homogeneous coordinates of maximum modulus $A$, evaluation of the
reduced forms for $F^n$ bounds the logarithmic coordinate heights
by $h_n+D_n\log A=O_A(D_n)$, where $h_n$ is the coefficient
height in Lemma~\ref{lem:height}. Thus the orbit of $\one$ attains
the supremum. The general upper bound for arithmetic degrees
is due to Matsuzawa \cite[Theorem~1.4]{Matsuzawa}.
\end{proof}

\subsection{Choosing the input cluster}

As in Section~\ref{sec:quotient} we omit the isolated vertices.
Let $B_n$ be the largest multiplicity of a rational Laurent prime
in any coordinate of $F^j$ for $1\le j\le n$, or zero if there
are no such factors. By Lemma~\ref{lem:first},
$B_n=\max_{p\in\mathcal P,\,1\le j\le n}\|v_{p,j}\|_\infty$
with the same convention.

\begin{proposition}\label{prop:comparison}
If $\delta>1$, then for all sufficiently large $n$,
\begin{equation}\label{eq:comparison} D_n\asymp M_n(x;x)+B_n\asymp M_n(x;x)+\|K^n\|. \end{equation}
We take $\|K^n\|=0$ when $H=0$.
\end{proposition}

\begin{proof}
Widths bound multiplicities, so $B_n\ll\max_{j\le n}D_j\ll D_n$
by Lemmas~\ref{lem:axes} and~\ref{lem:backward}. We also have
$M_n(x;x)\ll D_n$ by Lemma~\ref{lem:height}. If their sum were
$o(D_n)$ along a subsequence, then every coordinate $P$ of $F^n$
would have $U(P)=O(D_n)$, $m(P)=o(D_n)$ and largest multiplicity
$o(D_n)$. Lemma~\ref{lem:variance} would give
$\log P(\one)=\log\|P\|_1=o(D_n)$, contrary to
Corollary~\ref{cor:ones}.

Write $\rho=\rho(K)$. For $\rho\le1$, \eqref{eq:order-rec} bounds
$B_n$ by a polynomial, so $B_n=o(D_n)$. For $\rho>1$, let $\nu+1$
be the largest size of a Jordan block for an eigenvalue of modulus
$\rho$. Then
\[ B_n\ll 1+\sum_{j<n}\|K^j\|\asymp\|K^n\|\asymp n^\nu\rho^n \]
by \eqref{eq:order-rec}. In either case the second comparison
follows from the first and \eqref{eq:q-degrees}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
For $\delta=1$ the claim follows from \eqref{eq:upper}. Suppose
$\delta>1$. By Corollary~\ref{cor:transfer} and
Lemma~\ref{lem:height}, it suffices to choose $u$ so that
$M_n(u;x)=o(D_n)$ is impossible along any subsequence.

If $\rho\le1$, take $u=x$ by Proposition~\ref{prop:comparison}.
For $\rho>1$, use $\nu$ as in its proof. If no $p\in\mathcal P$
satisfies
\begin{equation}\label{eq:full} \|v_{p,n}\|\asymp n^\nu\rho^n, \end{equation}
then $B_n=o(n^\nu\rho^n)$ by Lemma~\ref{lem:order-growth} and
finiteness of $\mathcal P$. Again $u=x$ works by the first
comparison in \eqref{eq:comparison}.

Otherwise fix $p$ satisfying \eqref{eq:full}. If $m_x(p)>0$, take
$u=x$. If $m_x(p)=0$, the multivariate Kronecker theorem and
irreducibility give $p=\Phi(x^\alpha)$ up to a unit, for a
cyclotomic polynomial $\Phi$ and a primitive exponent $\alpha$.
Choose $j$ with $\alpha_j\ne0$ and take $u=\mu_j x$. Every
nonzero integral Laurent polynomial in $x$ has nonnegative measure
in $u$. Indeed, after substituting $x_j=E_j/u_j$, a power of
$E_j$ clears the denominators in the Laurent ring, and $m_u(E_j)=0$.
Applying Jensen's formula in $u_j$ to each linear factor of $\Phi$
gives
\[ m_u(p)=|\alpha_j|\deg(\Phi)\int_{\T^{d-1}}\log^+|E_j|\,d\mu>0, \]
since $E_j(\one)=2$. Here we can reverse $\alpha$ because
$m_u(x^\alpha)=0$.

In both cases, factoring out the full power of $p$ and applying
Gauss's lemma gives
$M_n(u;x)\ge m_u(p)\|v_{p,n}\|_\infty\gg\|K^n\|$.
If $M_n(u;x)=o(D_n)$ along a subsequence, then
$M_n(u;u)=o(D_n)$ there by Corollary~\ref{cor:transfer}.
But \eqref{eq:comparison} in the cluster $u$ would imply
$D_n\ll\|K^n\|$ along that subsequence, a contradiction. Here
we used that the grading actions are conjugate and that changing
coordinates affects degrees by bounded factors.

Appendix~\ref{app:algorithm} gives a finite test for
\eqref{eq:full} and finds a suitable $p$ whenever one exists.
\end{proof}

\section{Mutation words and growing triangles}\label{sec:words}

We now study the maxima in Theorem~\ref{thm:words}. Throughout, the
input cluster $x$ is fixed. In an infinite mutation class we shall
construct a word along which the logarithm of the largest Mahler
measure grows at least as fast as the Fibonacci sequence. The
same golden ratio $\varphi=(1+\sqrt5)/2$ occurs in the growth of classical Markov triples.
Spalding and Veselov \cite[Theorem~1]{SV} showed that the largest
Lyapunov exponent on the Markov tree is $\log\varphi$.

\subsection{Estimates for a single mutation}

Write $B_t=(b_{ij}(t))$ and $X_t$ for the exchange matrix and the
cluster after $t$ mutations. Here $X_t$ refers to a fixed word, and we suppress $t$ in the
matrix entries when the time is clear. If the next mutation is at $j$, then
\[ X_{t+1,j}=\frac{A+C}{X_{t,j}},\qquad A=\prod_i X_{t,i}^{[b_{ij}]_+},\qquad C=\prod_i X_{t,i}^{[-b_{ij}]_+}. \]
We also consider the largest logarithmic height at the point $\one$,
namely $\mathcal H_n=\max_{|w|\le n,\,i}\log X_{w,i}(\one)$. The
values at $\one$ are positive integers. By positivity of the Laurent
coefficients, $\mathcal M_n\le\mathcal H_n$.

We first bound the matrix entries along any word. Let
$h_t=\max(1,\max_{i,j}|b_{ij}(t)|)$. After mutation at $k$, every
edge for which either entry exceeds the previous bound in absolute
value points from a former incoming neighbor of $k$ to a former
outgoing neighbor. Indeed the correction along such a directed path
determines the new sign whenever the absolute value increases past
that bound. The incoming and outgoing neighbors are disjoint. Thus no directed
path of length two can contain two such edges. At the next mutation
one factor in each correction is therefore at most $h_{t-1}$ in
absolute value, so for $t\ge1$,
\[ h_{t+1}\le h_t(1+h_{t-1}),\qquad \log(2h_{t+1})\le\log(2h_t)+\log(2h_{t-1}). \]
It follows that $\log(2h_t)=O_B(\varphi^t)$. In a finite mutation class $h_t$ is bounded.

A single mutation at time $t$ has projective degree $O_d(h_t)$. For the height
$H_t=\max_i\log X_{t,i}(\one)$ along the word, the exchange relation
gives $1+H_{t+1}\ll_d h_t(1+H_t)$, since the denominator is at least
one. Multiplying these bounds and using submultiplicativity of
projective degree gives
\begin{equation}\label{eq:words-rough}
 \log(1+\mathcal D_n+\mathcal H_n)\ll_B
 \begin{cases}
   n+1 & \text{if the mutation class is finite},\\
   \varphi^n & \text{otherwise}.
 \end{cases}
\end{equation}

On the input torus we compare $\log|A+C|$ with
$\max(\log|A|,\log|C|)$. Their difference can be arbitrarily
negative, but its mean absolute value grows at most logarithmically
in the degrees.

\begin{lemma}\label{lem:words-angle}
Let $\epsilon=\log|A+C|-\max(\log|A|,\log|C|)$. Then
$\E|\epsilon|\ll_d\log(2+\mathcal D_{t+1})$. In particular, for
every $i\ne j$,
\begin{equation}\label{eq:words-mean} m(X_{t+1,j})+m(X_{t,j})\ge |b_{ij}|\,m(X_{t,i})-O_B(\varphi^t). \end{equation}
\end{lemma}

\begin{proof}
Consider a nonzero Laurent polynomial $P$ with exponents in
$[-L,L]^d$. Write $\partial_i$ for differentiation with respect to $x_i$.
Fix all angles except that of $z=x_i$. Factoring in
$z$ gives, almost everywhere,
\[ \frac{z\partial_z P}{P}=a+\sum_{\nu=1}^r\frac{z}{z-\beta_\nu},\qquad |a|\le L,\qquad r\le 2L. \]
Here $a$ is the least exponent of $z$, and $\beta_1,\ldots,\beta_r$
are the nonzero roots, counted with multiplicity.
The circle integral of $|z-\beta|^{-1/2}$ is bounded uniformly in
$\beta\in\C$, since the arc on which $|z-\beta|<s$ has length
$O(s)$ for $0<s<1$. Subadditivity of the square root and Jensen's
inequality give, successively,
\[ \E\left|\frac{x_i\partial_i P}{P}\right|^{1/2}\ll 1+L,\qquad \E\log\left(1+\left|\frac{x_i\partial_i P}{P}\right|\right)\ll\log(2+L). \]

Let $J_t=(x_i\partial_i X_{t,k}/X_{t,k})_{k,i}$ be the logarithmic
Jacobian matrix. By Lemma~\ref{lem:axes} the last bound applies to
each entry of $J_t$ and $J_{t+1}$ with $L=\mathcal D_{t+1}$.
Each mutation has logarithmic Jacobian determinant $-1$, so
$\det J_t=\pm1$. Each entry of $J_{t+1}J_t^{-1}$ is therefore,
up to sign, a fixed polynomial in the entries of the two matrices.
It satisfies the same logarithmic bound since for any fixed
polynomial $Q$ we have
$\log(1+|Q(v)|)\ll_Q 1+\sum_i\log(1+|v_i|)$.

If column $j$ is zero then $\epsilon=\log 2$. Otherwise, for
$b_{ij}\ne0$, the chain rule gives
\[ (J_{t+1}J_t^{-1})_{ji}=|b_{ij}|\begin{cases} A/(A+C)&(b_{ij}>0),\\ C/(A+C)&(b_{ij}<0). \end{cases} \]
Since the two fractions sum to one, the larger of their moduli,
$e^{-\epsilon}$, is at most one plus the modulus of this entry.
Together with $\epsilon\le\log 2$ this proves the first assertion.
To bound the maximum from below, use the monomial containing
$X_{t,i}$ if
$b_{ij}\ne0$, and either monomial otherwise. All the other factors
have nonnegative measure. Integrating and applying
\eqref{eq:words-rough} proves \eqref{eq:words-mean}.
\end{proof}

\subsection{Positive measure in three mutations}

\begin{lemma}\label{lem:words-three}
At a seed reachable from $x$, choose adjacent vertices $i,j$ and mutate
successively at $i,j,i$. At least one cluster variable occurring
in the three exchange relations has positive Mahler measure in $x$.
\end{lemma}

\begin{proof}
Suppose all these measures vanish. At each step $A$, $C$ and $A+C$
have measure zero, the last by the exchange relation. By the
multivariate Kronecker theorem and positivity at $\one$, inversion
$x\mapsto x^{-1}$ multiplies these three polynomials by monomials
$x^\alpha,x^\beta,x^\gamma$, respectively. Thus $Z=A/C$ satisfies
$(x^{\alpha-\gamma}-1)Z=1-x^{\beta-\gamma}$.
If one exponent difference vanishes, both do. Then
$Z(x^{-1})=Z(x)$, so the differential of $u\mapsto\log Z(e^u)$
vanishes at $u=0$. This is impossible. In positive logarithmic
coordinates the current cluster is a diffeomorphism, and the
exchange column defining $\log Z$ is nonzero.

Differentiating at $\one$ now gives
$Z(\one)(\alpha-\gamma)=-(\beta-\gamma)$. Hence for a primitive
integer vector $v$ and positive integers $p,q$ we have
$\alpha-\gamma=pv$, $\beta-\gamma=-qv$ and
\[ Z=\frac{1-z^{-q}}{z^p-1},\qquad z=x^v. \]
The function $u\mapsto\lim_{s\to\infty}s^{-1}\log Z(e^{su})$ has gradients
$-pv$ and $-qv$ on $v\cdot u>0$ and $v\cdot u<0$, respectively.
It also equals the pairing of the exchange column with the tropical
map of the preceding word. On every full-dimensional region of
linearity the matrix of this map is integral and unimodular. Thus
both gradients have the same gcd of entries as the exchange column.
We conclude that $p=q$ and $Z=z^{-p}$.

We have proved that the exchange ratio at each of the three
mutations is a nonconstant Laurent monomial in $x$. To see the
contradiction, write $Z_\ell=\prod_h X_{t,h}^{b_{h\ell}}$.
At mutation $k$ the matrix and exchange formulas give
\[ Z'_k=Z_k^{-1},\qquad Z'_\ell=Z_\ell Z_k^{[b_{k\ell}]_+}(1+Z_k)^{-b_{k\ell}}\quad(\ell\ne k). \]
The first mutation inverts $Z_i$. The second multiplies the
result by a monomial times a nonzero power of $1+Z'_j$.
Since $Z'_j$ is a nonconstant monomial, this cannot give a
monomial at the third mutation.
\end{proof}

\subsection{Infinite mutation classes}

\begin{proposition}\label{prop:words-infinite}
If the mutation class of $B$ is infinite, then
$\log\mathcal M_n\asymp\log\mathcal D_n\asymp\varphi^n$ for all
sufficiently large $n$.
\end{proposition}

\begin{proof}
The upper bounds follow from \eqref{eq:words-rough}. We work in a
connected component with unbounded entries. It has at least three
vertices, since in size two mutation just changes signs. Mutation
preserves connectivity, as any edge it removes can be replaced by a
path through the mutated vertex.

Let $\Delta$ be a positive diagonal symmetrizer, so that $\Delta B$
is skew-symmetric. The skew-symmetric matrix
$\Delta^{1/2}B_t\Delta^{-1/2}$ obeys the same mutation rule.
We call the absolute value of its $ij$ entry the \emph{length}
$a_{ij}=\sqrt{|b_{ij}b_{ji}|}$ of the edge $i,j$. There is a
constant $0<c_0\le1$ with $|b_{ij}|\ge c_0a_{ij}$ for every
ordered pair at every step. Choose $L$ with $c_0L\ge20$ and reach
an edge of length at least $L$.

\smallskip
\noindent\emph{Producing a triangle.}
Alternate mutations at the two vertices of this edge. Write $j_t$
for the successive mutated vertices, starting at $t=0$ on this
part of the word. By choosing the first vertex we can arrange
$b_{j_{t+1},j_t}>0$ immediately before each step. For a third
vertex $h$, let $g_t=-b_{h,j_t}$ just before step $t$. The other
entry $b_{h,j_{t+1}}$ then equals $g_{t-1}$ for $t\ge1$. Hence
\begin{equation}\label{eq:words-alt} g_{t+1}=c_t[g_t]_+-g_{t-1},\qquad c_t=|b_{j_t,j_{t+1}}|\ge20. \end{equation}
If $h$ was adjacent to either vertex, $(g_0,g_1)\ne(0,0)$ by
invertibility of mutation. Such an integer sequence eventually
satisfies $g_t>0$ and $g_t\ge g_{t-1}$. Indeed, two consecutive
nonpositive terms lead to a positive term within the next two
steps, and a strictly decreasing sequence of positive integers
is finite. From then on $g_{t+1}\ge19g_t$.

By connectivity we can choose such an $h$. The signs just found
give a cyclically oriented triangle in which the two lengths
incident to $h$ tend to infinity. Continue until all three lengths
stay at least $L$.

\smallskip
\noindent\emph{Producing a large measure.}
By Lemma~\ref{lem:words-three}, in the next three mutations a
variable $Y$ of positive measure occurs at a vertex of the
triangle or at a vertex adjacent to it. For a factor in an
exchange monomial we take the seed just before that exchange.
Choose an edge of the triangle avoiding the vertex of $Y$, with
at least one of its vertices adjacent to $Y$. Keep $Y$ fixed and
alternate mutations along the chosen edge, again starting at
$t=0$. If $r$ mutations preceded this alternation, then
\eqref{eq:words-alt} applied to the vertex of $Y$ and
\eqref{eq:words-mean} give, for all large $t$,
\[ m(X_{r+t+1,j_t})+m(X_{r+t,j_t})\ge c\,19^t-C\varphi^{r+t} \]
for a constant $c>0$ depending on $Y$. Thus at arbitrarily late
times $N$ one of the changing variables has measure larger than
any prescribed multiple of $\varphi^N$. The third variable in the
triangle is fixed. By
\eqref{eq:words-alt} applied to its vertex the triangle is again
cyclically oriented, with the chosen edge uniquely shortest.

\smallskip
\noindent\emph{Growth along the triangle.}
Choose such a time and from then on mutate opposite a shortest edge.
The triangle stays cyclically oriented. In nondecreasing order of
length, its sides follow the Markov recurrence
\[ (a,b,c)\longmapsto(b,c,bc-a),\qquad L\le a\le b\le c,\qquad bc-a\ge bc/2>c. \]
At total time $N$ let $R$ be the largest measure in the triangle.
Initially $R$ occurs at a vertex $i$ of the shortest edge. The edge
joining $i$ to the vertex $j$ about to be mutated has length at least $b$.
Choose the starting time so that $R\ge C_0\varphi^N$, where $C_0$
dominates the error constant in \eqref{eq:words-mean}. Then
\[ m(X_{N+1,j})\ge(c_0 b-2)R\ge \tfrac12 c_0 bR. \]
This is the new largest measure, and it exceeds $C_0\varphi^{N+1}$.
The vertex just mutated is opposite the new longest edge, so it
belongs to the next shortest edge. This proves the induction.

At each step the triple $\log(a/2),\log(b/2),\log(c/2)$ shifts by
one position, with the new last term at least the sum of the
preceding two. Since all three are positive, Fibonacci growth gives
$\log b\gg\varphi^N$, with the initial part of the word absorbed in
the constant. This proves the lower bound for $\log\mathcal M_n$.

For the degree bound, the variable $X_{N,i}$ of largest measure
lies in a nonisolated component, so it is primitive over $\Z$
by the argument in Section~\ref{sec:reduced}. A primitive Laurent
monomial has measure zero. Thus $X_{N,i}$ has at least two terms
and $U(X_{N,i})\ge1$. In the current
exchange, positivity implies that the support of either
summand lies in the support of $X_{N,j}X_{N+1,j}$. Additivity of
widths and Lemma~\ref{lem:axes} give
\[ c_0 b\le |b_{ij}|\,U(X_{N,i})\le U(X_{N,j})+U(X_{N+1,j})\ll_d\mathcal D_{N+1}. \]
Taking logarithms proves the second lower bound.
\end{proof}

\section{Finite mutation classes}\label{sec:finite}

Assume now that $B$ has finite mutation class. We will prove
\begin{equation}\label{eq:words-finite}
 1+\mathcal M_n\ll(n+1)\mathcal D_n,\qquad
 \mathcal D_n\ll(n+1)^6(1+\mathcal M_n).
\end{equation}
For the second inequality we need a pole of sufficiently large order
and an upper bound for the multiplicities of Laurent factors.

\subsection{A lower bound for the largest pole order}

Write $\mathcal B_n$ for the largest pole order in any initial variable among all
cluster variables reached from $B$ in at most $n$ mutations. Thus
$\mathcal B_n=\max_{|w|\le n,\,i,j}\bigl[(T_w(-e_i))_j\bigr]_+$.

\begin{lemma}\label{lem:words-poles}
We have $\mathcal D_n\ll_B(n+1)(1+\mathcal B_n)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:axes} the entries of $T_w(-e_i)$ are at least
$-1$. Since the possible tropical mutations form a finite set of
Lipschitz maps fixing the origin, for each fixed integer $a\ge0$
we have
\begin{equation}\label{eq:words-shift} 1+\mathcal B_{n+a}\ll_{B,a}1+\mathcal B_n. \end{equation}

Consider all loops returning the labeled matrix to $B$ without
relabeling. Let $J$ consist of the indices $j$ for which the $j$th
output of every such loop is an initial variable. Each loop
permutes the variables indexed by $J$. Indeed, if the $j$th
output is $x_k$ for some $j\in J$, prepending arbitrary loops
shows that $k\in J$, and the outputs are algebraically independent.
Let $I$ be the complementary set of indices.

For each $i\in I$, choose a loop $G$ with noninitial $i$th output.
By \eqref{eq:active-axis}, $T_w(e_i)$ is bounded above componentwise
by a fixed nonnegative linear combination of values of $T_w$ and
$T_w\circ T_G$ on negative coordinate vectors. The composition
corresponds to a word from $B$ of length at most $n+|G|$ when
$|w|\le n$. Hence the bound is $O_B(1+\mathcal B_n)$ by
\eqref{eq:words-shift}. Together with the negative coordinate
vectors this bounds the absolute values of all exponents in the
positions indexed by $I$. The support function description in
Lemma~\ref{lem:axes} therefore gives
\[ \|T_w(v)-T_w(v')\|_\infty\ll_B(1+\mathcal B_n)\|v-v'\|_\infty \quad\text{if }v_J=v'_J. \]

To handle $J$, fix for each reachable matrix $C$ a path $P_C$
back to $B$, of length at most a common constant $L$. Take $P_B$
empty. Write $w=(j_1,\ldots,j_m)$, $m\le n$, and let $P_t=P_{B_t}$.
Insert return paths and their inverses to obtain the loops
\[ G_t=P_t\circ\mu_{j_t}\circ P_{t-1}^{-1},\qquad G_m\circ\cdots\circ G_1=P_m\circ w. \]
Each loop has length at most $2L+1$. Each suffix of the composition
reduces to a word of length at most $n+2L$, so it satisfies the
same Lipschitz estimate by \eqref{eq:words-shift}.

Start at $e_j$ for $j\in J$. For $t=1,\ldots,m$ in turn,
replace the tropical map of $G_t$ by the permutation it induces
on the $J$-coordinates, setting the other coordinates to zero.
At each replacement the input to the loop is a coordinate vector.
The two outputs agree on $J$ and differ by a bounded amount on $I$,
since the loop has bounded length. Applying the remaining suffix
therefore gives two final values at distance $O_B(1+\mathcal B_n)$. After all
replacements the image is a coordinate vector. Summing the differences and applying
the uniformly Lipschitz inverse of $T_{P_m}$ gives
$\|T_w(e_j)\|_\infty\ll_B(n+1)(1+\mathcal B_n)$. The estimates on the
positive and negative coordinate vectors prove the claim by
Lemma~\ref{lem:axes}.
\end{proof}

\subsection{Multiplicity of Laurent factors}\label{sec:finite-orders}

\begin{lemma}\label{lem:orders-finite}
For every cluster variable $Y$ reached in at most $n$ mutations
and every geometric Laurent prime $p$ in the initial variables,
$\ord_pY\ll_B n+1$.
\end{lemma}

\begin{proof}
We may work one connected component at a time. We use two
consequences of the decomposition $v=h+c$ of the vector of orders
in Proposition~\ref{prop:valuation}.

First, suppose that the linear maps transporting gradings along
arbitrary mutation paths have uniformly bounded norm. Each mutation
adds a bounded error to the transported grading. Transporting each
error along the rest of the path and summing gives
$\|v\|=O_B(n+1)$. To check boundedness it suffices to start at one
representative of the mutation class, since we can reach every other
matrix by one of finitely many fixed paths and the grading maps are
invertible. In particular the argument applies in corank at most
one. Indeed, in corank one the primitive generators of the grading
lattices map to primitive generators, and there are only finitely
many matrices. This covers connected components of size one or two.

Second, it suffices to find a representative $C$ for which
\begin{equation}\label{eq:positive-test}
 h\in H_C,\quad h\ge0,\quad R_jh\ge0\text{ for every }j
 \qquad\Longrightarrow\qquad h=0 .
\end{equation}
This condition gives a uniform bound on the orders. Indeed,
if $\|h\|$ were unbounded at $C$, we could let $\|h\|$ tend to infinity
along a sequence for which $h/\|h\|$ converges. Since the variables
are Laurent polynomials, $v=h+O(1)\ge0$ and, after any next mutation
$j$, the new order vector satisfies $v'=R_jh+O(1)\ge0$. The limit
would be a unit vector contradicting \eqref{eq:positive-test}.
Boundedness at $C$ implies boundedness everywhere by appending
fixed paths back to $C$ and inverting their grading maps.

We can often check \eqref{eq:positive-test} starting at a leaf.
If $j$ is a leaf with neighbor $i$, the $j$th column equation
forces $h_i=0$, and $(R_jh)_j=-h_j$ forces $h_j=0$. Along a path
from a leaf, these zeros propagate up to and including the first
branching vertex. Indeed the equation at a vertex of valency two
forces one neighbor's value to vanish if the other is zero.

\smallskip
\noindent\emph{Matrices from surfaces.}
We first bound the grading maps for signed adjacency matrices of
triangulated marked surfaces. We use weights on the marked points,
as in Booker-Price \cite[\S3]{BP} and Zhong and Tang
\cite[\S4]{ZT}. We check directly how the weights change
under tagged flips.

Start with an ideal triangulation without self-folded triangles
\cite[Lemma~2.13 and Corollary~3.9]{FSTsurface}. Assign arbitrary
real weights to the punctures. Around each boundary component with
an even number of marked points assign alternating weights $a,-a$,
choosing $a$ independently for each component. Give weight zero to
the other boundary points. The weight of a tagged arc is the sum
of the weights at its two ends, counted with multiplicity, with a
minus sign for each notched end.

The exchanges are the Ptolemy and digon relations of Fomin and
Thurston \cite[Lemma~8.2, Definitions~8.4--8.5 and Theorem~8.6]{FTlambda}.
In a Ptolemy relation each product counts all four corners with
the same tags, including any identifications. In a digon relation
the opposite tags at the puncture cancel in the product of the
two radii, leaving the weights of the two outer corners, as on
either side of the digon. Replacing a loop around a puncture by
the product of the two conjugate radii preserves its weight for
the same reason. Boundary segments have weight zero. Thus all
terms of each exchange have equal weight and the weights transform
by \eqref{eq:grading}.

If the weights of the initial arcs vanish, the weights at the three
corners of each triangle have pairwise sums zero, since boundary
segments also have weight zero. Hence each corner has weight zero,
even when corners are identified. The dimension of this space of
gradings is therefore the number of punctures plus the number of
boundary components with an even number of marked points. This is
the full corank by \cite[Theorem~14.3]{FSTsurface}. As each basis
grading is transported, its entries belong to a finite set of signed
sums of two weights. This proves the required uniform bound.

\smallskip
\noindent\emph{Unfoldings.}
We use the classification and unfoldings in
\cite[\S4, Theorems~5.13 and~6.1, Table~6.3]{FeSTunfold}.
For $C=(c_{ij})$, the \emph{diagram} of $C$ records the directions and the edge
weights $|c_{ij}c_{ji}|$. Matrices with the same diagram are
conjugate by positive diagonal matrices, as is seen by passing to
their skew-symmetric rescalings. The change $C\mapsto DCD^{-1}$
intertwines grading maps via $h\mapsto D^{-1}h$ and preserves both
criteria.

In the non-skew-symmetric case, apart from seven exceptional
diagrams, each class has a representative with an \emph{unfolding}
to a surface matrix.
In an unfolding each vertex is replaced by one or more copies.
For every copy of $j$, the entries in its column indexed by copies
of $i$ sum to $c_{ij}$ and are either all nonnegative or all
nonpositive. Mutating all copies of one vertex simultaneously
preserves these properties for the new matrices. Thus assigning $h_i$ to each copy of $i$ embeds
$H_C$ into the unfolded grading space, and the commuting mutations
of the copies act on these weights by \eqref{eq:grading}.
Boundedness follows from the surface case. The same argument applies
to $G_2^{(*,*)}$ using the representative $G_2^{(3,3)}$ in
\cite[Table~6.3]{FeSTunfold}.

\smallskip
\noindent\emph{Exceptional classes.}
By the classification of Felikson, Shapiro and Tumarkin
\cite[Theorem~6.1]{FeST}, there are eleven exceptional
skew-symmetric classes. The finite and affine $E$ diagrams are trees
with a single branching vertex, so the leaf argument proves
\eqref{eq:positive-test}. For $X_7$ take three triangles
$c\to i\rightrightarrows j\to c$ sharing $c$. On each triangle
the grading equations give $2h_i=2h_j=h_c$, so the corank is one.
For $X_6$ replace one triangle by a leaf. Its column forces $h_c=0$,
so the leaf argument and the two remaining triangles give
\eqref{eq:positive-test}.

Among the six remaining non-skew-symmetric diagrams,
$\widetilde G_2,F_4,\widetilde F_4$ are paths. The same leaf
argument applies to them, regardless of the edge weights.

The last three classes of each kind admit a common argument.
We use the representatives in \cite[Definition~12.6 and
Figure~28]{FSTsurface} and \cite[Table~6.3]{FeSTunfold}.
There is a central pair $u,v$ with $c_{uv}=2$ and $c_{vu}=-2$.
Each arm consists of a path $v\to w\to u$ and a possibly empty
chain attached at $w$. Counting $w$ and the vertices in its
chain gives the following sizes.
\[
\begin{array}{lclc}
\toprule
 \text{Type}&\text{Arm sizes}&\text{Type}&\text{Arm sizes}\\
\midrule
 E_6^{(1,1)}&(2,2,2)&G_2^{(*,+)}&(2)\\
 E_7^{(1,1)}&(1,3,3)&F_4^{(*,*)}&(2,2)\\
 E_8^{(1,1)}&(1,2,5)&F_4^{(*,+)}&(3,1)\\
\bottomrule
\end{array}
\]
The leaf argument forces all weights on arms of size at least two
to vanish. If no arm remains, the equations at $u,v$ give
$h_u=h_v=0$. Otherwise only one vertex $w$ remains on the arms,
and both its edges have weight one. Thus $h_w=2h_u=2h_v$.
Now $(R_wh)_w=h_v-h_w\ge0$ forces all three weights to vanish,
which proves \eqref{eq:positive-test}.
\end{proof}

\subsection{Comparison of the growth rates}

We first compare degrees for different initial seeds. Let $A_n$
be the largest projective degree of a tuple obtained by at most
$n$ mutations from any reachable matrix, with the corresponding
cluster as input. By
Lemma~\ref{lem:axes}, this is comparable to the largest coordinate
degree. In particular $\mathcal D_{n+a}\ll_{B,a}\mathcal D_n$ for
each fixed $a\ge0$, by separating the last at most $a$ mutations and
using submultiplicativity. For a word starting at $C$, prepend the
path $P_C^{-1}$ from $B$ to $C$ used in the proof of
Lemma~\ref{lem:words-poles}. Composing the resulting map on the
right with $P_C$ recovers the original map. Since the paths $P_C$
have bounded lengths and degrees, we obtain
\begin{equation}\label{eq:words-start} \mathcal D_n\le A_n\ll_B\mathcal D_{n+L}\ll_B\mathcal D_n. \end{equation}

Each tropical map for a word of length at most $n$, from any
reachable matrix, has Lipschitz constant $O_d(A_n)$ by
Lemma~\ref{lem:axes}. In logarithmic coordinates on the positive
orthant, a mutation and its tropical version differ by at most
$\log 2$ in the sup norm. Replace the mutations one at a time by
their tropical versions, starting at the end of the word. At each
replacement the remaining composition is tropical, so the final
value changes by $O_d(A_n)$. The tropical map sends zero to zero.
Evaluating at $\one$ in the original coordinates therefore gives
$\mathcal M_n\le\mathcal H_n\ll_d n A_n$. This proves the first
inequality in \eqref{eq:words-finite}.

For the reverse bound write $D=\mathcal D_n$, $M=\mathcal M_n$
and $N=n+1$. For each cluster variable $Y$ reached in at most $n$
mutations we have $U(Y)\ll_d D$ and $\log(2+D)\ll_B N$ by
Lemma~\ref{lem:axes} and \eqref{eq:words-rough}. The multiplicity
of any rational Laurent prime is bounded by the multiplicity of
any of its geometric factors. Lemmas~\ref{lem:orders-finite}
and~\ref{lem:variance} therefore give
\[ \E\log^+|Y|\le m(Y)+\sqrt{\Var(\log|Y|)}\ll_B M+\sqrt{D(M+N^2)}. \]

If $\mathcal B_n=0$, Lemma~\ref{lem:words-poles} gives $D\ll_B N$.
Otherwise the same lemma gives $\mathcal B_n\gg_B D/N$. Choose $Y$
with a pole of order $\mathcal B_n$ along $x_i=0$ and write $A_i(Y)$ for
the coefficient of $x_i^{-\mathcal B_n}$. By \eqref{eq:low-slice} it is
divisible by $E_i^{\mathcal B_n}$. Jensen's formula applied to $x_i^{\mathcal B_n}Y$
as a polynomial in $x_i$ gives
\[ m(A_i(Y))\le m(Y),\qquad \E\log^+|A_i(Y)|\le\E\log^+|Y|. \]
If $E_i=2$, the first inequality implies $\mathcal B_n\log 2\le M$, and
we are done.

Otherwise a fixed unimodular monomial change in the variables
other than $x_i$ makes $E_i$ a monomial times $1+z^q$, with
$q\ge1$ and $z$ one of the new variables. This change preserves
Haar measure, and the $z$-width of $A_i(Y)$ is $O_B(D)$.
Every root of $1+z^q$ has multiplicity at least $\mathcal B_n$ in
$A_i(Y)$. Lemma~\ref{lem:disc} therefore gives
\[ (D/N)^2\ll_B \mathcal B_n^2\ll_B D\,\E\log^+|Y|\ll_B D\left(M+\sqrt{D(M+N^2)}\right). \]
Divide by $D$ and multiply by $N^2$. The arithmetic-geometric
mean inequality bounds the contribution of the square root by
$D/2+O_B(N^4(M+N^2))$. Thus $D\ll_B N^4(M+N^2)$, proving
\eqref{eq:words-finite}.

\begin{proof}[Proof of Theorem~\ref{thm:words}]
In a finite mutation class, splitting a word gives
$A_{n+m}\le A_n A_m$. Thus $n^{-1}\log A_n$ has a finite limit.
Changing the initial seed preserves the set of starting matrices
in the definition of $A_n$.
By \eqref{eq:words-start} and \eqref{eq:words-finite} the same
limit holds for $n^{-1}\log\mathcal D_n$ and
$n^{-1}\log(1+\mathcal M_n)$. In an infinite mutation class
Proposition~\ref{prop:words-infinite} gives the asserted growth
and the common infinite limit.

If $d\ge2$, we can preserve any given variable by appending
arbitrarily many mutations at a different position. Thus requiring
length exactly $n$ leaves the two maxima unchanged. If $B$ has
an edge, Lemma~\ref{lem:words-three} gives $\mathcal M_3>0$.
If $B=0$, a single mutation gives $2/x_i$. In either case
$\mathcal M_n$ is bounded away from zero for $n\ge3$, so we may
replace $\log(1+\mathcal M_n)$ by $\log\mathcal M_n$ in the limit.
\end{proof}

We also obtain the corresponding result for logarithmic heights at
$\one$ suggested in \cite[Remark~1.10]{Hone}. Indeed, positivity
and \eqref{eq:coeff} give
$\mathcal M_n\le\mathcal H_n\le\mathcal M_n+O_d(\mathcal D_n)$.
Hence $n^{-1}\log(1+\mathcal H_n)$ has the common limit of
Theorem~\ref{thm:words}.

\appendix

\Needspace{41\baselineskip}
\section{Variance of the logarithm}\label{app:variance}

\begin{proof}[Proof of \eqref{eq:var} in Lemma~\ref{lem:variance}]
We first assume that $P$ is squarefree in the Laurent ring over $\Q$.
Choose a variable of width $w>0$ and shift its lowest exponent to zero.
For almost every choice of the other angles, the resulting polynomial
in this variable has leading coefficient $a\ne0$ and distinct nonzero
roots $\alpha_1,\ldots,\alpha_w$. Indeed, both extreme coefficients
are nonzero polynomials in the remaining variables, and the
discriminant $\Delta$ is nonzero by Gauss's lemma and separability.
We take $\Delta=1$ when $w=1$.

On this circle let
\[ r_i=\max(1,|\alpha_i|),\qquad u_i=\alpha_i/r_i^2,\qquad M=\log|a|+\sum_i\log r_i. \]
By Jensen's formula $M$ is the mean of $\log|P|$ on the circle.
Factoring $P$ and reflecting roots outside the unit circle to
$1/\overline{\alpha_i}$ gives the Fourier coefficient
$-\sum_i u_i^k/(2k)$ at frequency $-k$ for $k>0$. For roots on
the circle this follows by taking radial limits in $L^2$.

For $i\ne j$ we have
$|1-u_i\overline{u_j}|\ge \frac{|\alpha_i-\alpha_j|}{r_i r_j}$.
There is equality for roots on opposite sides of the unit circle.
For roots on the same side the difference of the squares is
$(1-|u_i|^2)(1-|u_j|^2)$. The product of the right-hand sides over
ordered pairs $i\ne j$ is $|\Delta|\exp(-2(w-1)M)$.
Taking $t=e^{-1/w}$ and using $|1-tz|\ge t|1-z|$ for $|z|\le1$,
we obtain
\begin{align*}
 \sum_{k\ge1}\frac{t^k}{k}\left|\sum_i u_i^k\right|^2
 &=-\sum_{i,j}\log|1-tu_i\overline{u_j}|\\
 &\le w\log(2w)+(w-1)+2(w-1)M-\log|\Delta|.
\end{align*}
The diagonal terms use $1-t\ge1/(2w)$.

By Parseval the variance on the circle is
$\frac12\sum_{k\ge1} k^{-2}|\sum_i u_i^k|^2$.
The tail $k>w$ is at most $w/2$. For $k\le w$ we have
$k^{-2}\le e\,t^k/k$, so the remaining sum is bounded by $e/2$
times the preceding upper bound. Integrating over the other angles
and using $m(\Delta)\ge0$, we obtain an average conditional variance
at most $10w(m(P)+\log(2+w))$.

To sum these bounds, note that $\log|P|$ is in $L^2$ for every
nonzero Laurent polynomial. Indeed, the circle variance is at most
$\pi^2w^2/12$ by the Fourier formula, also for repeated roots.
Since $\log|a|\le M\le\log\|P\|_1$, induction on the number of
variables gives the assertion. By Parseval on the product torus,
the sum of the average conditional variances dominates the full
variance. Each nonconstant Fourier frequency contributes once for
every nonzero component. Summing over the variables and using
$w\le U$ proves \eqref{eq:var} for squarefree $P$.

For general $P$, the case $R=0$ is immediate. For $1\le j\le R$
let $P_j$ be the product of the primitive irreducible factors of
multiplicity at least $j$, each taken once. Then
$\sum_j U(P_j)=U$ and $\sum_j m(P_j)\le m(P)$. The centered
logarithm of $|P|$ is the sum of those of the $|P_j|$.
The triangle inequality in $L^2$ followed by Cauchy--Schwarz gives
\[ \Var(\log|P|)\le 10 U\left(m(P)+\sum_{j=1}^R\log(2+U(P_j))\right). \]
Concavity bounds the sum by $R\log(2+U/R)$.
\end{proof}

\Needspace{10\baselineskip}
\section{Computing the contribution of the grading action}\label{app:algorithm}

For Theorem~\ref{thm:recovery} we need the fastest growth among
the vectors of orders $v_{p,n}$ for $p\in\mathcal P$. For
Theorem~\ref{thm:fixed} we need the same calculation restricted
to $\mathcal A$. We first show how a valuation on the quotient
produces a grading vector after finitely many iterates. We then
compute the growth rates from these vectors and explain how to
determine $\mathcal A$.

\subsection{Orders on the quotient torus}
For $p\in\mathcal P$ consider the discrete valuations
\[ \xi_{p,n}(R)=\ord_p(R\circ f^n)\qquad(R\in\Q(q)^\times). \]
Recall that $p$ has a representative in the quotient variables
$q_1,\ldots,q_r$. For a valuation $\xi$ write
$w(\xi)=(\xi(q_i))_{i=1}^r$. For $q_i=x^{\beta_i}$ we have
$w(\xi_{p,n})_i=\beta_i\cdot v_{p,n}$. Thus $w(\xi_{p,n})=0$ exactly
when $v_{p,n}\in H$.

\begin{lemma}\label{lem:boundary}
Whenever $w(\xi_{p,n})=0$, the valuation $\xi_{p,n}$ is the order
along a rational Laurent prime of the quotient torus. Only finitely
many distinct valuations $\xi_{p,n}$ have $w(\xi_{p,n})\ne0$.
\end{lemma}

\begin{proof}
The quotient map preserves logarithmic volume up to sign. In fact,
$F$ does so, and by \eqref{eq:q-split} the logarithmic derivatives
in the $t$-directions give the matrix $K$ of determinant $\pm1$.
Thus
\[ (f^n)^*\bigwedge_{i=1}^r d\log q_i =\pm\bigwedge_{i=1}^r d\log q_i. \]
If $w=w(\xi_{p,n})=0$, then $f^n$ is regular with values in the
torus at a general point of $p=0$, and this identity makes it a
local isomorphism there in the complex topology. The image has
closure a divisor, and its local equation pulls back with order
one. This proves the first assertion over $\Q$, since the map
and the original divisor are defined over $\Q$.

Suppose $w\ne0$. The integral vector $w$ is bounded by
\eqref{eq:ratio-orders} applied to the fixed basis characters.
We show that only finitely many valuations occur for each $w$.
Work on a geometric component of $p=0$. Since $v_{p,n}\notin H$,
the remainder in \eqref{eq:remainder} is nonzero. By
Proposition~\ref{prop:valuation} one of the nonconstant exchange
ratios has order zero and residue $-1$ after pullback by $F^n$.
Its exponent belongs to $L$. Taking the primitive part gives
a quotient character $Z$ of weight zero for $w$ and a root of
unity $\zeta$ such that $(f^n)^*(Z-\zeta)$ has order one.
The possibilities for $(Z,\zeta)$ are finite, since the exchange
matrix is $B$ after every loop.

Choose a quotient character $U$ of least positive $w$-weight $b$.
Extend $Z$ to a basis $Z,V_1,\ldots,V_{r-2}$ of the kernel of
$w$ on the character lattice. These choices can be fixed for
each $w,Z$. Together with $U$ they give a basis of all quotient
characters. Replace $U$ by $\tau=(Z-\zeta)^b/U$. This changes the
logarithmic volume form only by a sign, since the additional
differential is a multiple of $dZ$. The pullbacks of
$Z,V_1,\ldots,V_{r-2},\tau$ are units at the generic point of
our component. By the volume identity they are local coordinates
at a general point, with the divisor given by $Z=\zeta$ in these
coordinates. Consequently the valuation on rational functions
is determined by substituting $U=(Z-\zeta)^b/\tau$ and taking the
order at $Z=\zeta$ with $V_i,\tau$ independent. The finite data
$w,Z,\zeta$ therefore determine the valuation.
\end{proof}

\subsection{Reduction to finitely many grading vectors}

Let $\mathcal S\subseteq\mathcal P$ be a set for which the sequences
in Lemma~\ref{lem:first} starting outside $\mathcal S$ are finite
and known. Denote their union by $\mathcal E$. For
$\mathcal S=\mathcal P$ we simply take $\mathcal E=\varnothing$.

For each $p\in\mathcal S$, find the least $n_p\ge1$ for which
$w(\xi_{p,n_p})=0$ and $\xi_{p,n_p}$ is the order along a prime
outside $\mathcal E$. For a given $n$ we need only compute
$w(\xi_{p,n})$ and, when it vanishes, test whether
$\xi_{p,n}(e)>0$ for any $e\in\mathcal E$. These are polynomial
divisibility tests. The search terminates. Otherwise
Lemma~\ref{lem:boundary} and finiteness of $\mathcal E$ would force
a repetition. Since $f$ is birational, a repetition at times
$i<j$ implies $\xi_{p,j-i}=\xi_{p,0}=\ord_p$. This already meets
the stopping condition by Lemma~\ref{lem:first}.

Let $h_p=v_{p,n_p}\in H$ and denote the prime at this time by $p'$.
For every $m\ge0$ we have
\[ v_{p,n_p+m}=K^m h_p+v_{p',m}. \]
Indeed a coordinate of $F^m$ has the form $x^\alpha R(q)$.
After composition with $F^{n_p}$, its order along $p$ is
$\alpha\cdot h_p+\ord_{p'}R$. The two terms are the corresponding
entries on the right by homogeneity and the definition of $p'$.

If $p'$ never occurs in an iterate, the second term vanishes
identically. Otherwise $p'$ is the $a$th prime, counting from zero,
in the sequence of some $p''\in\mathcal S$, because $p'$ lies
outside $\mathcal E$. By \eqref{eq:first}, for $n\ge n_p$,
\begin{equation}\label{eq:delay} v_{p,n}=K^{n-n_p}h_p+v_{p'',n-N_p},\qquad N_p=n_p+a\ge1, \end{equation}
where a negative index denotes zero. We omit the last term when
$p'$ never occurs. We will not need to decide which case holds.

\begin{proposition}\label{prop:compute}
The largest pair $(\theta,k)$ of Lemma~\ref{lem:order-growth}
among $p\in\mathcal S$ is the largest exponential base and
corresponding polynomial exponent among the vectors $K^n h_p$.
If either family is polynomially bounded, so is the other.
In the exponential case we can find a prime attaining the largest
pair by linear algebra over the algebraic numbers.
\end{proposition}

\begin{proof}
Iterate \eqref{eq:delay}. Each step decreases the time by at
least one. There is at most one summand $K^j h_p$ for each
$j$, and the final remainder belongs to a finite list of vectors
$v_{p,i}$ with $i<n_p$. Thus a polynomial bound on the powers
gives a polynomial bound on the orders. A bound $O(n^k\theta^n)$
with $\theta>1$ gives the same bound on the orders by geometric
summation. Conversely, each $K^{n-n_p}h_p$ is a difference of at
most two vectors of orders. This proves the equality of the
largest pairs, which we can compute by decomposing the $h_p$
into generalized eigenspaces.

For the resulting $\theta>1$ and $k$, let $c_p$ be the Ces\`aro
limit of $v_{p,n}/(n^k\theta^n)$ for $n\ge1$. By
Lemma~\ref{lem:order-growth} these limits are nonnegative and
are nonzero exactly for the maximizing primes. Averaging
\eqref{eq:delay} as in \eqref{eq:order-expansion} gives
\[ c_p=\theta^{-n_p} \frac{(K-\theta I)^k\pi_\theta h_p}{k!\,\theta^k} +\theta^{-N_p}c_{p''}, \]
again omitting the last term if necessary. Consider the largest entry
among all the $c_p$. It is positive, and the last term contributes
strictly less than this maximum because $N_p\ge1$. Thus for some $p$
the explicitly known first term has a positive entry. Any such
$p$ satisfies $c_p\ne0$, so testing only the first terms suffices.
\end{proof}

Taking $\mathcal S=\mathcal P$ decides whether \eqref{eq:full}
holds for some prime, and gives one if it does. This completes
the procedure in Theorem~\ref{thm:recovery}.

\subsection{Recognizing the primes of positive measure}

It remains to compute $\mathcal A$. A primitive rational Laurent
prime has measure zero precisely when it is a cyclotomic polynomial
in a primitive character, up to sign and a monomial. We can check
this by testing collinearity of the exponents and then testing
the univariate polynomial in the primitive direction. For example,
in degree $s$ we need only test roots of unity of order at most
$2s^2$, by the elementary bound $\phi(m)\ge\sqrt{m/2}$ for Euler's
totient function.

\begin{lemma}\label{lem:torsion}
If all primes in a sequence of Lemma~\ref{lem:first} have
measure zero, that sequence is finite.
\end{lemma}

\begin{proof}
Suppose we have an infinite sequence. Choose a geometric component
of the first divisor and follow its strict transforms. Each is
given by $x^{\beta_a}=\zeta_a$, with $\beta_a\in L$ primitive and
$\zeta_a$ a root of unity. All $\zeta_a$ belong to the same number
field $\Q(\zeta_0)$. Indeed, the open isomorphism defining strict
transform is defined over $\Q$. If one component meets its image,
so do all its conjugates. The transform of our component is thus
geometrically irreducible and defined over $\Q(\zeta_0)$, and its
binomial equation gives the assertion inductively. The possible
roots of unity are therefore finite.

We show that the exponents $\beta_a$ are bounded as well. Write
$T=x^{\beta_a}\circ F=A/B$ with $A,B$ coprime complex Laurent
polynomials and set $Q=A-\zeta_a B$. Let $\mathcal L$
be the fixed finite set of geometric primes dividing the coordinates
of $F$. All factors of $A,B$ belong to $\mathcal L$. By strict
transform, the only other factor of $Q$ is
$x^{\beta_{a+1}}-\zeta_{a+1}$, with multiplicity one.

First we bound the multiplicities in $A$ and $B$ independently
of $a$. A nonzero Laurent polynomial with $t$ terms has order
at most $t-1$ along any torus divisor. Indeed, choose an Euler
derivation $D=\sum_i c_i x_i\partial/\partial x_i$ with distinct
eigenvalues on the monomials. If the order were at least $t$,
the first $t$ derivatives, starting with order zero, would all
vanish on the divisor. Inverting the Vandermonde matrix would
force every monomial to vanish there.

Choose $D$ with $DT\ne0$. Logarithmic differentiation gives
\[ \frac{T}{T-\zeta_a}=\frac{DQ/Q-DB/B}{DA/A-DB/B}. \]
Multiplying both numerator and denominator on the right by
$(x^{\beta_{a+1}}-\zeta_{a+1})\prod_{l\in\mathcal L}l$ gives
Laurent polynomials with a bounded number of terms, independent
of $a$. In fact each logarithmic derivative is a constant plus
a sum of multiples of $Dl/l$ over the distinct factors, and the
one varying factor is a binomial. Subtracting one gives the same
bound for a representation of $\zeta_a/(T-\zeta_a)$. At a zero
of $T$ the first fraction has the same order of vanishing as $T$.
At a pole of $T$ the second vanishes to the order of the pole.
The bound for polynomials with few terms therefore bounds all
multiplicities in $A$ and $B$.

Consequently the supports of $A$ and $B$ each have diameter at
most a fixed constant $C$, since only monomial translations and
scalar factors remain unrestricted. Suppose
$\|\beta_{a+1}\|>2C$. Reduce $A=\zeta_a B$ modulo
$x^{\beta_{a+1}}-\zeta_{a+1}$. In each support the exponents are
distinct modulo $\Z\beta_{a+1}$. They must therefore match in
pairs across the two supports. The differences in these pairs
are all the same multiple of $\beta_{a+1}$, since any two
differences are at distance at most $2C$. The coefficients then
agree up to a common scalar. Thus $T$ is a monomial up to
a scalar, with exponent a nonzero multiple of $\beta_{a+1}$.
The exponent is primitive. Indeed, the orders of $x^{\beta_a}$
along the coordinate hyperplanes have greatest common divisor
one, so it is not a proper power in $\C(x)$. Birational pullback
preserves this property. The exponent is therefore
$\pm\beta_{a+1}$.

During any consecutive run of such steps, say from $i$ to $j$,
we obtain
$x^{\beta_i}\circ F^{j-i}=c x^{\pm\beta_j}$ with $c\ne0$.
The neighboring-cluster argument in \eqref{eq:neighbor-order}
now gives $\|\beta_j\|_\infty\le\|\beta_i\|_1$ exactly, since all
prime orders of this monomial vanish. At the start of each run
either $i=0$ or $\|\beta_i\|\le2C$. This proves the uniform bound.
Only finitely many binomials can occur, contradicting the distinct
times of first occurrence in Lemma~\ref{lem:first}.
\end{proof}

Starting at each $p\in\mathcal P$, compute strict transforms until
either a prime has positive measure or the sequence ends. By
Lemma~\ref{lem:torsion} this determines $\mathcal A$ and lists all
primes in the sequences starting outside it. We can now take
$\mathcal S=\mathcal A$ in Proposition~\ref{prop:compute}, obtaining
$(\theta_x,k_x)$ as claimed in Theorem~\ref{thm:fixed}.

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used ChatGPT 6.2 Astra to explore proof arguments and revise the exposition. 
The authors take full responsibility for the mathematical content.

\Needspace{39\baselineskip}

\end{document}